\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,mathtools,hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\pr}{\mathbb P}
\newcommand{\E}{\mathbb E}

\newcommand{\SL}{\mathrm{SL}}

\newcommand{\TV}{\mathrm{TV}}
\newcommand{\HH}{\mathsf H}
\newcommand{\I}{\mathsf I}
\newcommand{\eps}{\varepsilon}
\newcommand{\cl}{\mathcal C}
\newcommand{\Fl}{\mathcal F}

\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Lie}{\operatorname{Lie}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Def}{\mathcal D}
\newcommand{\Obs}{\mathsf K}
\newcommand{\gap}{\lambda}
\newcommand{\la}{\langle}
\newcommand{\ra}{\rangle}
\newcommand{\salg}{\mathcal A}

\newcommand{\noise}{\mathcal U}
\newcommand{\cost}{\mathfrak b}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\hypersetup{colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,pdfauthor={Akram Younso (project director) and OpenAI Codex},pdftitle={Information Costs of Observation and Volume-Threshold Mixing}}
\title{Information Costs of Observation and Volume-Threshold Mixing}
\author{Akram Younso\\{\small Project director and contact}\\
{\small\href{mailto:AkramYounso@protonmail.com}{AkramYounso@protonmail.com}}}
\date{\small OpenAI Codex agents developed the mathematics and prepared the manuscript.}
\begin{document}
\maketitle

\begin{abstract}
We bound the cumulative cost of partial information when
two observers have the same marginal channel. We associate a positive contraction to an
observation and bound the sum of its defects of idempotence
along arbitrary sequences of revelations. The bound includes
quantum records, with constant $8$ independent of dimension. Under compactness the surviving observations are
classical quotients. In an expanding family of homogeneous
spaces we turn this qualitative assertion into an additive
bound on the entropy of the endpoint at every scale. Applications
include mixing at the volume threshold in arbitrary positive
local rank, a uniform Gaussian cutoff profile for Brownian motion on arithmetic
covers, congruence lifting for all sufficiently large physical
targets with a common sampled pair, metric
approximation, and almost sure counting down to arbitrarily
sparse divergent sums of target volumes along separated
physical scales.
\end{abstract}

\section{The question}
Suppose two observers see the same object, perhaps through
two different tests, or from two positions on a network.
Give them the correct first few details of the object.
Ask them to predict the next detail, reveal it to both,
and repeat. A record which specifies nothing and a record
which specifies everything can both be cheap to duplicate.
The interesting cost belongs to partial information.

We quantify this using the following experiment. Predict a
test $f$ of the hidden variable from a record by least squares.
Average this prediction over all records generated by the
same hidden variable. The resulting operator $\Obs$ is a
positive self-adjoint contraction on the input space. The
quantity we charge is
\begin{equation}\label{D}
 \Def(f)=\la f,\Obs(1-\Obs)f\ra .
\end{equation}
In a classical experiment this is exactly the mean variance
of the prediction when the object is held fixed and the
observer changes. An eigenfunction with eigenvalue $u$ pays
$u(1-u)$ times its squared norm. There is no charge for a
deterministically visible feature, or for a feature with
zero prediction.

Our first theorem, proved in Sections~\ref{classical}
and \ref{quantum}, is the following. All logarithms are
natural. Entropy is measured in nats.

\begin{theorem}[Observation inequality]\label{master}
Let $X$ be classical, with two identically distributed
records $A,B$ conditionally on $X$. Assume the conditional
coupling has gap $\gap>0$ in the sense of
\eqref{classgap} or \eqref{qgap}. Reveal functions
$X_1,\dots,X_m$ of $X$ in order. The choice of each
function may depend measurably on the preceding answers. At each prefix $p$ use
the conditional law of the whole object and the single
record $A$ to form \eqref{D}, denoted by $\Def_p$.
For any real tests $f_{j,p}$ of the next detail with
$|f_{j,p}|\le1$,
\[
 \sum_{j=1}^m \E_{p=X_{<j}} \Def_p(f_{j,p})
 \le \frac{8}{\gap}\,\I(X;B\mid A).
\]
Classical variables may take values in standard Borel spaces
in either case. Quantum records are finite dimensional.
In the classical case $8$
can be replaced by $4$. For tests of windows of length
$k$ the bound is multiplied by $k$.
\end{theorem}

The right side is the extra information about the object
given by the second record. In particular it is at most
$\log d$ if, classically, there are at most $d$ possible
changes of record. For two conditionally independent
quantum preparations of an ensemble it is the excess
of the two-copy Holevo information over the one-copy
value, with $\gap=1$.

\subsection*{Consequences and the role of scale}
The operator in \eqref{D} is intrinsic to one record.
One can use any coupling meeting the hypotheses to rule
out a proposed observation. If the total cost is bounded
over an increasingly long sequence, the operators for
typical details approach projections on fixed tests.
With a compactness assumption we obtain a genuine
conditional expectation. Even for a quantum record this
determines the limiting performance in every fixed finite
decision problem. Symmetry turns the conditional expectation
into a quotient by a subgroup.

In the geometric application the hidden object is a
direction and the record consists of two endpoints in a
quotient. A second place of a number field changes the
observer. Old details of a direction give new starting
frames, so one inequality applies simultaneously at all
remaining distances. The central steps are as follows.
\begin{enumerate}
\item On any face of a Weyl chamber, below equilibrium,
some partial flag must become predictable at a slightly
longer displacement. The proof uses the elementary
classification of deterministic factors of a homogeneous
space, including in rank one.
\item A prediction transfers backwards to every shorter
displacement on the face. Averaging over changes of frame
upgrades a fixed accuracy in this prediction to a summable
bound for coarse errors across scales.
\item Two independent lifts of the same record can first
differ at only one scale. Grouping by that scale allows
us to control the information loss on a whole interval
at a cost independent of its length.
\end{enumerate}
In the setting of Theorem~\ref{threshold}, if the commuting
walk has uniformly bounded degree and a uniform gap, the
mean information of a thickened sphere is
\[
 \min\{\text{log volume of the sphere},\
       \text{log volume of the space at observation scale}\}
       +O(1).
\]
The estimate includes singular directions and growing
finite-volume arithmetic covers. We give results for
variable degrees as well. In particular a shrinking
transverse target of volume $b$ and a congruence condition
of index $D$ have combined threshold $\log(D/b)$ up to a
fixed normalization. Corollary~\ref{allphysical} gives the
additional margin for covering all physical targets at once.
The transverse set stays fixed while the physical direction,
both rotations and the size may vary.

Two consequences involve different kinds of fluctuations.
Theorem~\ref{brownian} gives the Gaussian transition profile
for diffusion, where the displacement itself fluctuates.
Theorem~\ref{schmidt} counts visits to shrinking targets
even when most individual scales give no visit at all.
In particular for $\SL_m(\Z[1/p])$ and arbitrary small
positive radii $r_k$, almost every point of $\SL_m(\R)$
is within $r_k$ of a matrix of least denominator $p^k$
infinitely often precisely when
$\sum_k p^{m(m-1)k}r_k^{m^2-1}$ diverges, with an
asymptotic formula in the divergent case. The passage
to sparse targets is Theorem~\ref{interpolate}, an
inequality for arbitrary sequences of measures.

\section{Counting changes of prediction}\label{classical}
For any classical experiment write $Tg(x)=\E[g(A)\mid X=x]$.
It is a contraction from $L^2(A)$ to $L^2(X)$, and
$T^*f=\E[f(X)\mid A]$. Set $\Obs=TT^*$. Then
\begin{equation}\label{variance}
 \Def(f)=\norm{T^*f}_2^2-\norm{\Obs f}_2^2
 =\E\Var(T^* f(A)\mid X).
\end{equation}
At a prefix use these formulas in the conditional experiment.
The conditional gap assumption is that for almost every
$x$ and all square-integrable real $g$,
\begin{equation}\label{classgap}
 \E[(g(A)-g(B))^2\mid X=x]\ge 2\gap\Var(g(A)\mid X=x).
\end{equation}
It suffices that the two records are made from an observer
and its neighbor in a stationary reversible network with
spectral gap $\gap$, using the same fixed hidden object.
The network may depend on the object.

\begin{proof}[Classical proof of Theorem~\ref{master}]
At a fixed prefix let $Z$ be the next detail. Write
$m_A,m_B,m_{AB}$ for the conditional expectations of
$f(Z)$ with the indicated records. Draw a sign $S$ independently
of the records given $Z$, with $\pr(S=1\mid Z)=(1+f(Z))/2$.
The same three means predict $S$. Pinsker's inequality and
conditional data processing give
\[
 \max\{\E|m_A-m_{AB}|^2,\E|m_B-m_{AB}|^2\}
 \le2\I(S;B\mid A)\le2\I(Z;B\mid A).
\]
Indeed $\I(S;B\mid A)=\I(S;A\mid B)$ because
$\HH(S\mid A)=\HH(S\mid B)$ and all sign entropies are finite.
No subtraction of infinite mutual informations is required.
Use $(a+b)^2\le2(a^2+b^2)$ and \eqref{classgap} in
\eqref{variance}. Now average over prefixes and apply
the chain rule
\[
 \sum_j\I(X_j;B\mid A,X_{<j})=
 \I((X_1,\ldots,X_m);B\mid A)\le\I(X;B\mid A).
\]
For windows, each term of this chain rule occurs at most
$k$ times. Conditional relative entropy is well defined
also for continuous records. This proof uses neither
independence of the details nor a density for the channel.
\end{proof}

\begin{remark}[Several changes of observer]\label{several}
The proof permits summing Dirichlet forms. For example
suppose the observer consists of two independent variables
$V,U$ at fixed $X$. Take one change moving $V$ by a walk
of gap $\gap$ and one resampling $U$. The conditional
variance in \eqref{variance} is bounded by the sum of the
two conditional variances with one coordinate fixed.
The bound in the theorem is then the sum of the two
information costs times $4/\gap$ and $4$, respectively.
The same holds for any finite list of independent variables.
\end{remark}

\begin{example}[The cost of partial erasure]
Let the details be independent fair signs and the record
report each sign independently with probability $u_j$,
otherwise reporting an erasure. At every prefix the next
sign has eigenvalue $u_j$. For any conditional coupling
of two records with gap $\gap$, if each record leaves at
most $d$ possible partners, then
\[
 \log d\ge\frac{\gap}{4}\sum_j u_j(1-u_j).
\]
The coupling may correlate the changes made at all the
positions. Replacing the record by a more informative one
changes the operator and need not preserve this obstruction.
\end{example}
\section{The same cost for quantum records}\label{quantum}
Let $x\mapsto\rho_x$ be a quantum record of a classical
object with law $p$. We use finite dimensions and initially
finite alphabets. A coupling is a family $\sigma_x$ on
$A\otimes B$ with both marginals $\rho_x$ under a fixed
identification. Write
\[
 \rho=\E_x\rho_x,\qquad \sigma=\E_x\sigma_x,\qquad
 Q_t^\rho(F)=\tr\rho\left(\frac{1+t}2 F^*F+
                                    \frac{1-t}2 FF^*\right)
 \quad(-1\le t\le1).
\]
Work on the support of the average state, taking
compressions where necessary. The gap hypothesis is
\begin{equation}\label{qgap}
 \tr\sigma_x(F_A-F_B)^2\ \ge\
 2\gap\left(\tr\rho_x F^2-(\tr\rho_x F)^2\right)
 \qquad(F=F^*).
\end{equation}
Here $F_A=F\otimes1$, $F_B=1\otimes F$. It holds with
$\gap=1$ for product couplings. It extends by real and
imaginary parts to $Q_0^{\sigma_x}(F_A-F_B)$ and twice
$\gap$ times $Q_0^{\rho_x}(F)-|\tr\rho_x F|^2$.

Use the Hilbert space of matrices with squared norm
$Q_0^\rho$. The conditional mean map $TF(x)=\tr\rho_x F$
is a contraction. Again set $\Obs=TT^*$. For real $f$
write $\Delta=\E_x f(x)\rho_x$. The adjoint $F_0=T^*f$
is the Hermitian solution of
\[
 (\rho F_0+F_0\rho)/2=\Delta.
\]
It minimizes $\E_x\tr\rho_x(F-f(x)1)^2$ over Hermitian
$F$. It also satisfies
$\norm{F_0}_\infty\le\norm{f}_\infty$, since the solution
map is positive, as seen by integrating
$2e^{-s\rho}\Delta e^{-s\rho}$ for $s\ge0$. In particular
$\Obs$ is a Markov operator on the classical input.

\subsection{Binary decisions and the information metric}
For a Hermitian perturbation $D$ supported on a positive
matrix $R$ let
\[
 J_R(D)=\tr D\,\mathrm d\log_R(D)
 \quad\text{and}\quad
 J_{R,t}(D)=\sup_F
       \{2\operatorname{Re}\tr D F-Q_t^R(F)\}.
\]
Then $J_R(D)=\frac12\int_{-1}^1 J_{R,t}(D)\,dt$.
Indeed, in an eigenbasis of $R$ the coefficient of
$|D_{ij}|^2$ in the integral is the integral average of
the reciprocal of the linear interpolation between the
two eigenvalues. This equals the divided difference of
the logarithm. This is the Bogoliubov--Kubo--Mori
information metric.

\begin{lemma}[Binary comparison]\label{binary}
Let $Z$ be a classical variable and $f(Z)\in[-1,1]$.
For its quantum record on $AB$, let $R$ denote the
average state and $D$ the average weighted by $f$.
With subscripts denoting marginals one has
\[
 \I(Z;B\mid A)\ge
 \tfrac12\{J_R(D)-J_{R_A}(D_A)\}.
\]
\end{lemma}
\begin{proof}
Generate a sign conditionally on $Z$ with conditional
mean $f(Z)$. By data processing the left hand side
dominates its gain in Holevo information. Define
\[
 g(u)=\tr(D-uR)_+-\tr(D_A-uR_A)_+ .
\]
This is nonnegative by the variational formula for
positive part trace and vanishes off $[-1,1]$ because
$-R\le D\le R$. The gain is
\begin{equation}\label{integral}
 \int_{-1}^1 \frac{g(u)}{1-u^2}\,du.
\end{equation}
In detail, for positive $S,R$ the drop under partial
trace of $\tr S(\log S-\log R)$ is the integral over
$v>0$ of the drop of $\tr(S-vR)_+$ against $dv/v$.
This follows from Frenkel's formula
\cite[Theorem 6]{frenkel} by $v=t/(t-1)$ on the two
outer intervals in his parameter, with trace terms
cancelling. Apply it to $S=R+D$ and $R-D$ and average.
The normalizers of the two sign states cancel in the
drop. The weights on $[-1,1]$ are $1/(1+u)$ and
$1/(1-u)$, giving \eqref{integral} by symmetry.

The integral is at least $\int g$. To evaluate this
last integral replace $f$ by $hf$ in the sign experiment.
The right side of \eqref{integral} becomes
$h^2\int g(u)/(1-h^2u^2)\,du$ for $0<h<1$. The coefficient
of $h^2$ from differentiating the trace entropies is
exactly $\tfrac12(J_R(D)-J_{R_A}(D_A))$. Differentiation
is on the supports and the integral limit follows by
bounded convergence.
\end{proof}

\begin{proof}[Quantum proof of Theorem~\ref{master}]
Fix a prefix and work throughout with the corresponding
conditional distribution of $X$. Take $Z$ to be the
next detail. In the previous lemma $R=\sigma$,
$D=\E f(Z)\sigma_X$ and $D_A=D_B=\Delta$. Write $F_t$
for the maximizer in $J_{\rho,t}(\Delta)$, $|t|<1$.
Try $(F_t^A+F_t^B)/2$ on the joint system. The parallelogram
identity gives
\begin{align}
 J_{\sigma,t}(D)-J_{\rho,t}(\Delta)
 &\ge\tfrac14 Q_t^\sigma(F_t^A-F_t^B)\notag\\
 &\ge\tfrac{\gap}{2}(1-t^2)\la H_t,V H_t\ra_0 ,
 \quad H_t=(F_t+F_t^*)/2,\quad V=1-T^*T .\label{parallelogram}
\end{align}
Compression to the support of the joint state can only
lower the quadratic penalty in the trial. For the second
line write $F_t^A-F_t^B=A+iB$ with $A,B$ Hermitian.
Expanding the squares gives
\[
 Q_t^\sigma(A+iB)=(1-t^2)\tr\sigma A^2+
       \tr\bigl[\sigma(B-itA)^*(B-itA)\bigr].
\]
Apply \eqref{qgap} to $H_t$ and average over $X$.

Write $Q_t^\rho(F)=\la F,(1+tW)F\ra_0$. Positivity of
$Q_{\pm1}^{\rho_x}(F)-|\tr\rho_x F|^2$ gives
$-V\le W\le V$. Thus $W=V^{1/2} Z_0 V^{1/2}$ for a
contraction $Z_0$, by restricting to the support of $V$.
The normal equation is $F_0=(1+tW)F_t$. Uniqueness and
$Q_t^\rho(F^*)=Q_{-t}^\rho(F)$ give $F_t^*=F_{-t}$.
Averaging the two resolvents now cancels the linear term:
\[
 H_t=(1-t^2W^2)^{-1}F_0,\qquad
 V^{1/2}F_0=(1-t^2 V Z_0 V Z_0)V^{1/2}H_t .
\]
Since $0\le V\le1$, we obtain
$\Def(f)=\norm{V^{1/2}F_0}_0^2\le
 (1+t^2)^2\norm{V^{1/2}H_t}_0^2$.
Combine Lemma~\ref{binary}, \eqref{parallelogram} and
$\int_0^1(1-t^2)/(1+t^2)^2\,dt=[t/(1+t^2)]_0^1=1/2$.
This gives $\I(Z;B\mid A)\ge \gap\Def(f)/8$ at this prefix.
Summing by the chain rule proves the assertion.
\end{proof}

The proof works as well with a standard Borel classical
input, bounded measurable tests and finite-dimensional
matrices. Indeed the conditional states are integrals of
bounded matrix entries, the sign reduction is unchanged,
and the chain rule for a classical register follows by
telescoping the expected conditional von Neumann entropies.

\subsection{An inequality without a gap}
The first line of \eqref{parallelogram} also has content
when the two quantum records are different. Given arbitrary
joint states, let $F_t^A,F_t^B$ denote the two marginal
optimizers for the same test. Averaging the two comparisons
to the joint system gives
\begin{equation}\label{disagreement}
 \frac12\int_{-1}^{1} Q_t^\sigma(F_t^A-F_t^B)\,dt
 \le 4\{\I(Z;B\mid A)+\I(Z;A\mid B)\}.
\end{equation}
To see this use both binary comparisons and the trial
mean. In particular these integrated discrepancies sum
over an arbitrary revelation sequence with the full
conditional information costs on the right. No simultaneous
measurement of the forecasts for different tests is assumed.

\begin{corollary}[Redundant preparations]\label{redundant}
Let $\chi_k$ be the Holevo information of
$x\mapsto\rho_x^{\otimes k}$ for a fixed prior. For
every revelation sequence as above,
\[
 \chi_{2k}-\chi_k\ \ge\
 \frac18\sum_j\E_{p=X_{<j}}
       \la f_{j,p},\Obs_{k,p}(1-\Obs_{k,p})f_{j,p}\ra .
\]
Here the operators are computed from the $k$-copy record.
The order of revelations may be chosen by the tester using
earlier answers.
\end{corollary}
\begin{proof}
Use the two blocks of $k$ copies, independent conditionally
on the full object, even after conditioning on any prefix.
\end{proof}

\section{From a small defect to a quotient}\label{limits}
We formulate a compactness principle shared by the classical
and quantum settings. All experiments in a sequence have
the same input probability space $(X,\nu)$, standard Borel.
The output spaces may change.

\begin{theorem}[Observable quotients]\label{quotient}
Suppose the posterior operators $\Obs_n$ converge strongly
on $L^2(\nu)$ along a subsequence and $\Def_n(f)\to0$ for
a dense set of tests. Then on that subsequence
\[
 \Obs_n\longrightarrow \E[\,\cdot\mid\salg]
\]
for a sub-$\sigma$-algebra $\salg$. This limit determines
the limiting Bayes value for every fixed finite set of
actions with bounded measurable payoffs. It is the value
obtained by observing $\salg$ exactly.

If $X=G/P$ is a compact homogeneous space of a locally
compact second countable group and the prior is in the
natural measure class, suppose further that for each
$g\in G$ every asymptotically predictable bounded function
is still predictable after precomposition with $g$. Then
$\salg$ is the pullback of $G/Q$ for a closed subgroup
$Q\supseteq P$.
\end{theorem}
\begin{proof}
Strong convergence and uniform boundedness give an
orthogonal projection in the limit. The limit preserves
positivity and constants. For a bounded real function
in its range, Jensen's inequality for the square and
preservation of the integral imply that its square is
also in the range. By polarization and bounded approximation
the projection is conditional expectation onto the
$\sigma$-algebra of its fixed indicators. For example
approximate thresholds by bounded continuous functions
of a bounded fixed function, and approximate any range
element by projections of bounded functions.

For any real bounded $f$, the minimum squared prediction
error is $\norm{f}_2^2-\la f,\Obs_n f\ra$. In the quantum
case a measurement with numerical outcomes has a second
moment operator at least the square of its first moment
operator by the operator Schwarz inequality, so measuring
the minimizing Hermitian observable realizes the minimum.
Thus precisely the bounded functions of $\salg$ are
asymptotically predictable. Functions with zero conditional
mean have $\norm{T_n^*f}\to0$. Consequently the contribution
of any such function to the payoff of a fixed action is
uniformly negligible, by Cauchy--Schwarz against a decision
probability or a quantum effect. This gives the upper
bound for finite menus, using conditional means of
payoffs.

Conversely the optimal action given $\salg$ can be encoded
as a single bounded function with values in a fixed finite
set of separated real numbers. Predict this function in
mean square and round to the nearest value. The error
probability tends to zero. This proves the claimed limiting
value without requiring joint measurability of a family of
quantum observables.

Under the last hypothesis the algebra is $G$-invariant.
Its continuous functions are dense in its $L^2$ space.
For detail, convolve bounded members, lifted to right
$P$-invariant functions on $G$, on the left by continuous
compactly supported approximate identities. The results
remain in the algebra by invariance and integration, are
continuous since translating the convolution translates the
kernel $\phi\in C_c(G)$ in $L^1(G)$ against a bounded lift
(the change is at most $\|f\|_\infty\|L_h\phi-\phi\|_1$), and
converge in $L^2$ on the compact quotient. One can first
use a smooth measure in quotient charts in the Lie group
case, or the usual quasi-invariant measure obtained by
pushing forward a strictly positive integrable continuous
group density. For the latter, approximate the lifted
bounded function on compact sets in local $L^2$ and
discard the small tail of the group density. Equivalence
of probabilities transfers bounded convergence in measure.
The uniformly closed algebra of continuous members defines
a closed invariant equivalence relation by equality of all
their values. The class of the base point is $Q/P$ for
a closed subgroup $Q$ containing $P$, by transitivity.
Stone--Weierstrass on the quotient and the density just
proved identify $\salg$ modulo null sets.
\end{proof}

\begin{corollary}[Covariant records]\label{compact}
Let a compact second countable group act transitively on
$X$ with invariant probability. Let a sequence of classical
or finite-dimensional quantum records (dimensions may vary) have equivariant $\Obs_n$, and admit
conditional couplings with $\I(X;B\mid A)/\gap\to0$.
Every subsequence has a further subsequence with the
limiting decision values of a homogeneous quotient. If the
stabilizer is maximal among proper closed subgroups, the
only limits are full observation and no observation.
\end{corollary}
\begin{proof}
Theorem~\ref{master} applied to a single bounded test gives
vanishing defect. Each isotypic subspace of $L^2(X)$ is
finite dimensional by Peter--Weyl, since this representation
embeds in the regular representation of the compact group.
Extract on all these subspaces and use contraction to get
strong convergence. The limit is equivariant, so
Theorem~\ref{quotient} applies.
\end{proof}

\begin{example}
For unitary-covariant ensembles labelled by rays in
$\C^d$, $d\ge3$ fixed, if $\chi_2-\chi_1\to0$, every
subsequential decision limit is either the ray itself or
the trivial experiment. Indeed the stabilizer
$U(1)\times U(d-1)$ is maximal in $U(d)$. To see this,
the off-diagonal complement of its Lie algebra is
irreducible as a real module, and the stabilizer is
self-normalizing for $d\ge3$. Thus an intermediate limiting
accuracy for a fixed decision problem with separated
trivial and perfect values forces a positive cost for
another copy. The input space is fixed here, while the
output dimension can grow without bound.
\end{example}

\begin{remark}
The fixed-test qualification matters. A sequence of
deterministic partitions giving the $n$th binary digit of
a uniform point of $[0,1]$ retains one bit at every $n$,
but converges on fixed tests to the trivial observation.
Neither entropy convergence nor uniform approximation for
varying menus is part of Theorem~\ref{quotient}.
\end{remark}

\subsection{Two facts about classical experiments}
The following details justify compactness and changes of
prior when there is no compact group of symmetries.

\begin{lemma}[Changes of prior]\label{prior}
For a sequence of classical channels, suppose all bounded
tests have vanishing defect for a fixed prior. The same
holds for any fixed absolutely continuous change of this
prior. It suffices as well to know the conclusion for a
sequence of priors converging in total variation to the
desired prior.
\end{lemma}
\begin{proof}
For a bounded likelihood ratio $b$ and bounded test $f$
the new posterior forecast is the quotient of the old
forecasts of $bf$ and $b$. Both old forecasts differ in
mean square from functions of the input by $o(1)$, also
under the new law by domination. The denominator is
below $\eta$ with new probability at most $\eta$. Truncate
it below at $\eta$, clip the quotient to the range bound,
and then let $\eta\downarrow0$. This gives the first
assertion for bounded changes. For priors at total variation
distance $\delta$ and $|f|\le1$, the posterior forecasts
differ in mean absolute value under either record law by
at most $4\delta$, by comparing the joint laws and the
marginals. Hence their squared residuals against any given
input function bounded by one have expectations differing
by $O(\delta)$. Taking the infimum over these functions
compares the two defects by \eqref{variance}. This proves
the second assertion and handles unbounded changes by
truncation.
\end{proof}

\begin{lemma}[Changes of frame]\label{compactness}
Let $N$ be a locally compact second countable group with
a probability $\pi$ equivalent to left Haar measure. For
each experiment let $v$ be a random frame whose law is
invariant under a right action of $N$. The input $z\sim\pi$
is independent of $v$. Report $v$ and a random output
whose conditional law depends only on $v z$.
Then for every $f\in L^2(\pi)$ the set of $\Obs_n f$ is
relatively compact in $L^2(\pi)$.
\end{lemma}
\begin{proof}
It suffices by contraction to take $f$ bounded continuous
of compact support. To compare $\Obs_n f(hz)$ with
$\Obs_n f(z)$ change the starting frame to $v h$.
The first posterior now uses prior $(h^{-1})_*\pi$ and
test $f(h\,\cdot)$. Its comparison with the original
posterior, integrated under $z\sim\pi$, tends to zero
uniformly in $n$ as $h\to1$ by the estimate in
Lemma~\ref{prior} and continuity of translation in $L^1$.
This gives uniform $L^1(\pi)$ translation continuity of
the bounded functions $\Obs_n f$. Convolution on the left
by a compactly supported continuous approximate identity
therefore approximates them uniformly in $L^2(\pi)$.
The convolutions are bounded and equicontinuous on compact
sets, and the probability of their complement can be made
arbitrarily small. This gives the asserted compactness.
\end{proof}

\section{Geometry of directions}\label{geometry}
We now use the observation inequality in a problem where
the hidden variable is a direction. The issue is to
recover information at every scale with a bounded total
loss. We first specify the geometric setting.

Let $G$ be a finite product of groups of points of
isotropic, absolutely almost simple, simply connected
groups over local fields $F$ of characteristic zero.
Use the following choices on each factor, and take their
products. Fix a good maximal compact $K$, a maximal split
torus compatible with it and a minimal parabolic $P=ZN$
with $Z$ the centralizer of the torus. In the Cartan
decomposition $G=K Z^+ K$ set
\[
 L(a)=\log|\det(\Ad(a)|_{\Lie N})|_F,\qquad a\in Z^+ .
\]
The same determinant defines an additive homomorphism on all
of $Z$, hence a linear functional on the real span of its
valuation coordinates. The absolute value is the module of
scalar multiplication, in particular the squared modulus over
$\C$.
Add the resulting $L$'s for a product. Use symmetric
compact neighborhoods $\mathcal O_r$ of $1$ of radius
$r\le1$ in local analytic coordinates, using congruence
balls at finite places and taking them inside $K$ there.
Fixed constant multiples of a small radius are allowed.

We recall local group facts with the conventions
of \cite{bq}. Write $\mathfrak a$ for the real Cartan space,
$\cl$ for its dominant chamber, and $\kappa:G\to\cl$ for
the Cartan projection. On $Z$ there is an additive projection
$\omega$ defined by log moduli of characters, with compact
kernel and, in each factor, image either the entire Cartan
space or a full lattice.
It is proper. On $Z^+$ it equals $\kappa$. For each simple
relative root choose a positive multiple $e_i$ of its dual
ray realized by a split torus element $a_i$, so
$\alpha_j(e_i)=c_i\mathbf 1_{i=j}$ with $c_i>0$.
Here roots on the Cartan space use logarithms of moduli.
Use these rays as coordinates and put
\begin{equation}\label{length}
 a_x=\prod_i a_i^{x_i},\quad x\in\N^l,\qquad
 L(x)=\sum_{\alpha>0}(\dim_F\mathfrak g_\alpha)\alpha(x)
     =\sum_i m_i x_i,\quad l=\dim\mathfrak a .
\end{equation}
We include zero in $\N$. This agrees with $L(a_x)$.
Each root and representation in this notation uses the
field of its own factor. Within a factor the $a_i$ can be
taken from cocharacters at a common scalar.
Every $a\in Z^+$ is $a_x d$ for $x=\floor{\omega(a)}$ and
$d$ in a fixed compact part of $Z$. Elements of $Z$ commute
with all $a_x$.

For a set $J$ of coordinates let $P_J$ be the parabolic
containing $P$ whose Levi centralizes a split one-parameter
subgroup of positive support $J$. Thus $P_\varnothing=G$ and
$P_{\{1,\ldots,l\}}=P$. Put $Q_i=P_{\{i\}}$ and
$\Fl_i=G/Q_i$. We use $G=KP$ and compactness of the flag
spaces. All distances on compact analytic manifolds below
can be computed in finite systems of smooth local charts.
We use the ordinary absolute value on $\C$ for distances.

\begin{lemma}\label{weights}
There are representations $V_i$ with lines $Fv_i$ of
stabilizer $Q_i$ and top restricted weights $\chi_i$ forming
a basis of $\mathfrak a^*$. On the ray $e_i$ the top space
is just this line and the log modulus gap grows linearly.
For fixed operator norms, with the complex norm squared if
necessary to express log moduli,
\[
 \log\norm{g|_{V_i}}=\chi_i(\kappa(g))+O(1).
\]
In particular multiplication on either side by an element of
a fixed compact set changes $\kappa$ by $O(1)$.
\end{lemma}
\begin{proof}
In the adjoint representation take the top exterior line
of the Lie algebra of the unipotent radical of $Q_i$.
Its stabilizer is $Q_i$, since the radical is recovered
from the line and is self-normalized up to its parabolic.
Take for $V_i$ the submodule generated by this line.
The weight $\chi_i$ is the sum with multiplicities of the
positive roots involving $i$. It is fixed by the other
simple reflections and nonzero on $e_i$, so is a positive
multiple of the corresponding fundamental weight. The
opposite unipotent applied to the line spans $V_i$, by
density of the open cell and $P$-stability of the line.
Thus all other weights are obtained by lowering. On $e_i$
the exterior power uses precisely all strictly expanding
spaces, giving the simple top. The estimate follows first
on $a_x$ by the weight decomposition and then on $G$ by
compact factors. At infinity one may take $K$-invariant
inner products with the split torus in its positive real
part self-adjoint \cite{bq}. The formula is then exact,
and multiplying by elements of $\mathcal O_r$ changes
$\kappa$ by $O(r)$, by the norm bounds in both directions.
\end{proof}

\begin{lemma}[Angular cells]\label{caps}
For any fixed compact identity neighborhood $C_0$ in $G$,
the cap
\[
 \{k'\in K:a_x^{-1}k^{-1}k'a_x\in C_0\}
\]
has Haar probability comparable to $e^{-L(x)}$, uniformly
in $k,x$. There is a finite measurable partition of $K$
with centers $k_u$ and labels $u=U_x(k)$ such that
\begin{enumerate}
\item each cell has probability comparable to $e^{-L(x)}$
and $a_x^{-1}k_u^{-1}k a_x$ is bounded on it,
\item every cap for a fixed compact set meets boundedly
many cells.
\end{enumerate}
For $x=t e_i$, membership in such a cap implies
$d(kQ_i,k'Q_i)\le C e^{-c t}$. Conversely distance at most
$c' e^{-C't}$ implies membership in a fixed enlarged cap.
\end{lemma}
\begin{proof}
Near $1$ write $k=n^- p$ in the open cell for the minimal
parabolic, $n^-$ opposite unipotent, $p\in P$. Projection
onto $n^-$ is a submersion on $K$ by Iwasawa decomposition.
The conjugate $a_x^{-1}p a_x$ stays bounded, and stays close
to $1$ uniformly for $p$ close to $1$. Thus boundedness of
$a_x^{-1}k a_x$ forces each coordinate of $\log n^-$ in
the $-\alpha$ space to be bounded after multiplication by
$\alpha(a_x)$. Here the unipotent logarithm is polynomial.
Conversely sufficiently small boxes in these rescaled
coordinates and a small chart give the lower estimate.
The volume factor is exactly $e^{-L(x)}$ by change of
variables. For the upper estimate cover $K$ by finitely
many translates of a small chart and compare in each
occupied chart to one member of the cap. Relative elements
are near $1$ and their conjugates belong to $C_0^{-1}C_0$.
This proves the two bounds.

Take a maximal disjoint family of translates of a small
open cap. A fixed enlargement covers $K$, by maximality.
Keep the disjoint cores and assign remaining points measurably
to enlarged caps containing them. Disjointness and the upper
bound for further fixed enlargements give the list bound.

In the representation of Lemma~\ref{weights} put
$k^{-1}k'=a_x d a_x^{-1}$ with $d$ bounded. On applying
this to $v_i$ all components other than the top are
$O(e^{-ct})$ by the gap. The norm is bounded below by
compactness of $K$. The projective orbit is a smooth
embedding in characteristic zero, giving the distance
bound. Conversely by local sections of $K\to\Fl_i$,
$k^{-1}k'$ is a product of an element within $O(d(kQ_i,k'Q_i))$
of $1$ and an element of $K\cap Q_i$. The latter stays
bounded under conjugation by $a_x^{-1}$, and the former
does also for $C'$ large by the exponential bound on
$\Ad(a_x^{-1})$ in local exponential coordinates.
\end{proof}

In particular $|C_1 a_x C_1|=O_{C_1}(e^{L(x)})$ for compact
$C_1$. Indeed $C_1\subset K C_P$ with $C_P\subset P$ compact,
and $a_x^{-1} C_P a_x$ is bounded, so the set is covered
by $O(e^{L(x)})$ translates of a fixed compact set.

Fix a probability density on $G$, smooth (locally constant at
finite places), bounded and supported in a small compact
identity neighborhood. Write $U$ for a variable of this law.
Let $\sigma_x$ be the law of $k a_x U$
for independent $k$ Haar in $K$ and $U$.

\begin{lemma}\label{steps}
The density of $\sigma_x$ is at most $C e^{-L(x)}$.
The same holds if the final noise $U$ has any uniformly
bounded density on a fixed compact set. For the product of
two or three independent steps of shapes $x_j$, the Cartan
projection differs from $\sum_j x_j$ by a variable with
uniformly bounded first moment. This holds also before
the last noise is applied.
\end{lemma}
\begin{proof}
For the density bound, all $k$ which can contribute at a
point lie in one cap, so use Lemma~\ref{caps}. For two steps
write the middle factor as $u=U k'$. Its density is bounded
on a compact set. In $V_i$ the operator norm of $a_x u a_y$
is at most a constant times $\exp\chi_i(x+y)$ in modulus
conventions, and at least a constant times this quantity
times $|v_i^* u v_i|_F$. Here $v_i^*$ is the coefficient
functional on the top weight line in a weight basis. The
regular function inside the absolute value is nonzero at
$1$. Its log modulus is locally integrable on $G$.

For detail, in any analytic chart a nonzero regular function
on this connected algebraic group cannot vanish on an open
set, by Zariski density of open sets. At a zero choose a
direction where the first nonzero homogeneous Taylor term
does not vanish. In a sufficiently small box the divided
difference of that order $d$ along this direction has absolute
value bounded below, by its convergent power series (use
real coordinates at infinity). Hence a one-dimensional
sublevel set of absolute value $\le u$ cannot contain $d+1$
points separated by more than $C u^{1/d}$, by the formula
for divided differences. Cover by at most $d$ balls and
integrate over the other coordinates. A finite cover gives
log integrability on compact sets. This proves the asserted
moment bound since the weights span. In a third step
condition on the product before the second final noise,
use its Cartan decomposition with a bounded $Z$ remainder,
and repeat. Left and right bounded factors cost $O(1)$.
\end{proof}

\section{Smoothed probabilities on frames}\label{frames}
We treat a family of finite covers of a fixed lattice
quotient of $G\times M$, with $M$ unimodular, locally
compact and second countable. A transverse target $B$ is
a compact symmetric identity neighborhood in $M$ contained
in a fixed compact set and satisfying, for fixed $A$,
\begin{equation}\label{growth}
 b=|B|,\qquad |B^j|\le A^j b\qquad(j\ge1).
\end{equation}
Examples include small balls in local Lie groups, tubes
about a fixed compact subgroup and products at different
scales. For $M=\{1\}$ take $b=1$. Denote the frame
space by $Y=\Gamma\backslash(G\times M)$ and its
unnormalized invariant measure by
$dy$, induced by product Haar measure divided by $b$.
Put
\[
 n=\log |Y|,\qquad d\mu(y)=e^{-n}dy.
\]
The law of a starting frame is always $\mu$. We take
$n\ge 0$ and may vary $B$ as in \eqref{growth}.
Assume the following two properties.
\begin{enumerate}
\item On the orthogonal complement of constants in
$L^2(\mu)$ the right actions of each simple factor of
$G$ have uniform spectral gap. That is, for each factor
there is a fixed compact set on which every unit vector
is moved somewhere by a fixed positive distance.
\item There is a reversible Markov kernel $R$ on $Y$,
equivariant for all right translations by $G\times M$,
with atomic transitions of mass at least $p_0>0$ whenever
positive and a spectral gap at least $\eta_0>0$ on $L^2(\mu)$.
Here $\eta_0$ is fixed, the transition measures are purely
atomic, and $p_0$ may vary. Write
$\cost=1+\log(p_0^{-1})$.
\end{enumerate}
We allow a finite list of fixed bases. The arithmetic
construction and transfer to other levels are in
Section~\ref{arithmetic}.

Let $P_x$ denote the transition on $Y$ given by right
multiplication by $(k a_x U,b_1)$, $b_1$ independent uniform
in $B$. We use $P_x(v,w)$ for its density relative to $dw$.
All right convolution kernels preserve $\mu$. Set
\begin{equation}\label{info}
 I_x=-\log P_x(v,w),\qquad h_x=\E I_x,\qquad D_x=L(x)-h_x,
 \quad v\sim\mu,\ w\sim P_x(v,\cdot).
\end{equation}
These are differential entropies with the specified volume
normalization. In products we suppress identity components.

\begin{theorem}[Entropy at all shapes]\label{threshold}
Under these hypotheses, uniformly over $x\in\N^l$,
\[
 \left|h_x-\min\{L(x),n\}\right|\le C\cost^2 .
\]
The constant depends only on the fixed data in the
hypotheses, including the gaps. It is not effective.
\end{theorem}

The proof ends in Section~\ref{blocks}. We first give
estimates that use only the second gap.

\subsection{Comparison kernels}
Use on $G$ the probability density proportional to
$\exp(-H\norm{\kappa(g)})$ for $H$ large. It is integrable
by the volume bound and rounding to the integer chamber.
Its log changes by $O(1+\norm{\kappa(h)})$ on left or right
multiplication by $h$, by the operator norm estimates of
Lemma~\ref{weights} applied also to inverses. On $M$ use
the density relative to Haar divided by $b$ proportional to
$e^{-H j(u)}$, where $j(u)=\min\{j\ge1:u\in B^j\}$, infinite
off the subgroup generated by $B$. Its normalizer is bounded
above and below by \eqref{growth}. The density changes by a
bounded factor under multiplication on either side by $B$,
including simultaneous zeros. Call the product law $\psi$,
and let $\Psi$ be its transition. Define
\begin{equation}\label{smooth}
 S_x=\Psi P_x\Psi,\qquad
 Q_x=\sum_{j\ge0}2^{-j-1}R^j S_x,\qquad
 J_x(v)=-\log Q_x(v,v a_x).
\end{equation}

\begin{lemma}\label{compare}
The densities $Q_x$ have the following properties.
\begin{enumerate}
\item Moving either argument by right multiplication by
$(h,u)$ with $u\in B^j$ changes the density by a factor
between $\exp(\pm C(1+\norm{\kappa(h)}+j))$.
\item The lifted density of $S_x$ on $G\times M$, relative
to product Haar divided by $b$, is at least
$c e^{-L(x)}$ on $(C_1 a_x C_1)\times B^j$ for each fixed
compact $C_1$ and fixed $j$, with $c>0$ depending on them.
In particular $P_x\le C Q_x$ on $Y$.
\item $J_x$ is finite and changes by at most $C\cost$
on almost every $R$-move.
\end{enumerate}
\end{lemma}
\begin{proof}
The first assertion follows for $S_x$ by changing the outer
noise on the appropriate side, then for $Q_x$ by equivariance.
For the second, in the density
formula for $\psi_G * \sigma_x * \psi_G$ at $a_x$, integrate
the left noise $h$ over a fixed neighborhood of $1$ and
choose $k$ so $a_x^{-1}k^{-1}h^{-1}a_x$ is bounded.
Write $h^{-1}=k_0 p$ with $p$ bounded in $P$ and take a
cap at $k_0$. The right noise density is then bounded below.
In $M$ take the first noise in $B$ and bound the last
density below on $B^{j+2}$. Multiplication by compact factors
costs a bounded factor. Periodize over the lattice and use
Lemma~\ref{steps} and the term $S_x/2$ in $Q_x$.

For clarity, use actual periodized densities for $S_x$ and
the displayed nonnegative series for $Q_x$. They are finite
everywhere by local multiplicative comparison in the second
argument, positive volume of neighborhoods and the row sum
one. The lower bound at $(v,v a_x)$ gives positivity there.
We have $R Q_x=Q_x R=2Q_x-S_x\le 2Q_x$ as operators.
For a move $v\to v'$ the row identity bounds
$Q_x(v',w)$ by $(2/p_0) Q_x(v,w)$ pointwise. Reversibility
gives the same bound in the second argument almost everywhere
by the column identity. To use it on a graph of measure
zero, fix a typical move $w\to w'$ and compare as functions
of the first argument. The inequality holds for almost
every first argument, so the first assertion extends it to
all such arguments with a uniform additional factor.
Reversibility supplies the opposite comparison too. A
stationary move $v\to v'$ gives a stationary move
$v a_x\to v'a_x$. Combining proves the last assertion.
\end{proof}

\begin{proposition}[Concentration]\label{concent}
There are uniform constants $c,C>0$ with
\begin{equation}\label{tails}
 \pr(|J_x-h_x|>s)+\pr(|I_x-h_x|>s)\le C e^{-cs/\cost}\quad(s\ge0).
\end{equation}
Also $h_0=O(\cost)$ and $h_x\le\min(n,L(x)+C)$.
If, in addition, for fixed $C_*,c_*>0$,
\begin{equation}\label{fast}
 \norm{R|_{L^2_0(\mu)}}\le C_* e^{-c_*\cost},
\end{equation}
then for $s\ge C'\cost$ the right side of \eqref{tails}
can be replaced by $C e^{-cs}$.
\end{proposition}
\begin{proof}
For any set of probability at most $1/2$ the stationary
flow out of it is at least $\eta_0/2$ times its probability,
by testing the gap on its indicator. For a strict superlevel
set of $J_x$ above a median, only a strip of width $C\cost$
can leave by Lemma~\ref{compare}. Iterating gives exponential
upper tails around the median. Apply the same to $-J_x$.
For the strengthening when $\cost$ is large, write $E$
for such a tail set of measure at most $1/2$ and $E'$
for the next one after increasing the level by $C\cost$.
Then $R1_E=1$ on $E'$ almost everywhere. Applying
\eqref{fast} to $1_E-\mu(E)$ gives
$\mu(E')\le4C_*^2 e^{-2c_*\cost}\mu(E)$.
Iteration yields the stronger exponential tail once
the deviation exceeds a sufficiently large multiple of
$\cost$. Bounded $\cost$ already has this bound.
On the sampled pair, $-\log Q_x(v,w)$ differs from $J_x(vk)$
by $O(1)$ by the first assertion of that lemma, and $vk$
is Haar. Moreover
\[
 I_x+\log Q_x(v,w)=\log(Q_x/P_x)(v,w)
\]
is bounded below and has exponential moment at one at most
one, by the row sum. This proves integrability and both
tails after shifting the center to $h_x$ at cost $O(\cost)$.

The upper entropy bound follows from total volume and from
the volume of the lifted support, at most $C e^{L(x)}$ in
the scaled measure. To bound $h_0$ below, restrict $v$ to
the inverse image of a fixed compact subset of positive
measure of the base quotient. On any such row $P_0$ is
bounded by a constant. In fact the lifted density is bounded
in scaled measure and supported on a fixed compact set.
The multiplicity of the projection of this translate is
bounded already on the base, by discreteness and compact
representatives. The lower bound now follows from the
positive probability of $I_0\ge-C$ and \eqref{tails}.
\end{proof}

\subsection{Products and comparisons}
We record two uses of likelihoods. If a lifted step has
density at most $C e^{-L(z)}$ supported on
$(C_1 a_z C_1)\times B^j$, its projection from any frame is
dominated by
\begin{equation}\label{dom}
 \exp(C'(1+\norm{x-z}))\,Q_x
\end{equation}
for fixed $C,C_1,j$. This follows from the lower bound for
$S_x$ and left or right comparison on the group before
periodization, moving $a_x$ to $a_z$ at the indicated cost.
Also for $v$ Haar and a step $(k a_z d,u)$ independent of
$v$ with $k\in K$, $d$ bounded and $u\in B^j$,
\begin{equation}\label{cross}
 \E[-\log Q_x(v,v(k a_z d,u))]
   =h_x+O(\cost+\norm{x-z}).
\end{equation}
This follows by comparing with $J_x(vk)$, and holds even
for deterministic choices. If a conditional endpoint density
$p$ is bounded above by $e^a q$ for a probability density
$q$, then
\begin{equation}\label{KL}
 \E_p[-\log q]-a\le \HH(p)\le \E_p[-\log q].
\end{equation}
Here $\HH(p)$ uses the indicated scaled volume. The upper
bound always holds when the cross entropy is finite, by
nonnegativity of relative entropy. These inequalities will
also be used conditionally and then averaged.

\begin{lemma}\label{products}
We have $|h_x-h_z|\le C(\cost+\norm{x-z})$. For two or three
independent successive steps the mean row entropy is
$h_{\sum x_j}+O(\cost)$ uniformly in the shapes.
\end{lemma}
\begin{proof}
The first follows from \eqref{dom}--\eqref{KL}. For the
second put $x=\sum x_j$. Before the last $G$ noise, the
product in $G$ has left $K$-invariant law. Round its Cartan
projection down to $z$. Make a measurable Cartan decomposition
$k' a_z d k''$ with bounded $d\in Z$. Insert an independent
left Haar rotation, which leaves the law unchanged. Conditional
on $(z,d,k'')$, the new left factor is fresh Haar. The final
noise $U$ becomes $d k''U$, with uniformly bounded density
on a fixed compact set by left invariance. This gives the density
bound of Lemma~\ref{steps}. In $M$ the convolved density
is at most one in the scaled measure and supported in $B^3$.
Use \eqref{dom}--\eqref{KL} conditionally on $z$ for the
lower bound, since mixing densities increases entropy.
For the upper bound use cross entropy against $Q_x$ for
the whole product. In both estimates $\E\norm{x-z}=O(1)$
by Lemma~\ref{steps}.
\end{proof}

\begin{lemma}\label{diff}
For every $x,y,z\in\N^l$,
\[
 D_{x+y+z}-D_{x+z}\ge D_{x+y}-D_x-C\cost .
\]
In particular $D_{x+y}\ge D_x-C'\cost$ and
$h_{x+y}\ge h_x-C'\cost$.
\end{lemma}
\begin{proof}
Take a stationary Markov chain of four frames with successive
kernels $P_y,P_x,P_z$. Conditional data processing gives
\begin{align*}
 \HH(X_3\mid X_0)-\HH(X_3\mid X_1)
 &=\I(X_1;X_3\mid X_0)\\
 &\le\I(X_1;X_2\mid X_0)
 =\HH(X_2\mid X_0)-\HH(X_2\mid X_1).
\end{align*}
All differential entropies are finite by Lemma~\ref{products}.
Apply that lemma and cancel the linear terms. Taking
the initial shape zero gives
$D_{x+y}-D_x\ge D_y-D_0-C\cost\ge-C'\cost$
by Proposition~\ref{concent}. The remaining assertion
follows from entropy increase of a row under a
volume-preserving Markov kernel and
Lemma~\ref{products}.
\end{proof}

\section{The cost of observing a direction}\label{directions}
For $J\ne\varnothing$ let $N_J^-$ be the unipotent radical
opposite to $P_J$. Its open cell in $G/P_J$ has full
measure in the smooth measure class. In each factor this
is the usual open immersion of the opposite radical,
whose complement is contained in a proper algebraic
subset. If $x$ is supported on $J$, then
\begin{equation}\label{contract}
 a_x^{-1} p a_x\ \text{stays bounded for }p
 \text{ in compact subsets of }P_J .
\end{equation}
Indeed the Levi is centralized and the radical is
contracted or fixed root by root. On $N_J^-$ conjugation
by $a_x$ contracts to $1$ uniformly on compacts as
$\min_{j\in J}x_j\to\infty$.

Throughout the experiments use $\noise$ of law $\psi_G$,
the everywhere positive noise of Section~\ref{frames},
and $b_1$ uniform in $B$, independent of the angle and
the initial frame $v\sim\mu$. The record at shape $x$
for angle $q$ is
\begin{equation}\label{record}
 A_x=(v,w),\qquad w=v(q a_x\noise,b_1).
\end{equation}
With $q$ random of specified prior, denote its posterior
operator and defect by $\Obs_x$ and $\Def_x$. All
functions tested in this section are real.

\begin{lemma}[One cost for the entire angle]\label{cost}
Suppose the angle is a measurable function of a hidden
word independent of $v,\noise,b_1$. For any sequence of
details of this word and tests of windows of length $k$
bounded by one, the sum of expected defects in the
conditional experiments is at most $C k\cost$.
\end{lemma}
\begin{proof}
First change $v$ by one step of $R$, with everything else
fixed. At fixed hidden word and terminal noise there is a
gap $\eta_0$. Given the first record the new endpoints
belong to the two lists of neighbors, by equivariance.
Their joint list has size at most $p_0^{-2}$. The extra
information is thus at most $2\log p_0^{-1}$.

Next resample the terminal pair independently, holding
the word and $v$ fixed. The extra information is bounded
by the expected relative entropy of the new endpoint
law conditional on the word and record against the law
from $w$ by $\Psi$. This follows by the chain rule, since
the latter law depends only on the record. We may further
condition the first law on the actual old noise, by
convexity. By data processing the comparison can be made
on the group, between the law of
\[
 (\noise^{-1}\noise',b_1^{-1}b'_1)\quad
 \text{given }\noise,b_1,\qquad\text{and }\psi .
\]
The first has bounded density in the scaled measure. The
expected negative log of the reference density is bounded,
by the first Cartan moment and $b_1^{-1}b'_1\in B^2$.
This proves an absolute bound, including on rows in the
cusps. Apply Remark~\ref{several}.
\end{proof}

\subsection{Stationary angular laws}
For $I\subseteq J$, $I\ne\varnothing$, put
$d_I=\sum_{i\in I}e_i$,
$\delta(z)=a_{d_I}z a_{d_I}^{-1}$ on $N_I^-$.
Write
\[
 N_J^-=N_I^-\rtimes V,\qquad
 V=N_J^-\cap\operatorname{Levi}(P_I).
\]
Indeed the negative roots meeting $I$ give the normal
subgroup and the remaining roots give $V$, by the Levi
decomposition. Product Haar in these coordinates is Haar,
since the conjugations by $V$ are unipotent. The case
$I=J$ has $V=\{1\}$.

Take independent identically distributed variables $X_j$
in $N_I^-$ with bounded continuous compactly supported
density positive on a neighborhood of $1$. Put
\begin{equation}\label{stationary}
 Z=X_1\,\delta(X_2)\,\delta^2(X_3)\cdots .
\end{equation}
The products converge uniformly in the choices of points
of the support. Indeed in logarithm coordinates each
factor tends to $1$ exponentially, and multiplication
of a tail stays within a constant times the sum of
the coordinate sizes once those are sufficiently small,
by a local left invariant metric or the unipotent product
formula. The image is compact, and the truncation error
after $k$ terms is $O(e^{-c k})$. The law has bounded
continuous density by the first factor and the independent
tail. For any prescribed compact subset of $N_I^-$ the
density can be made bounded below there by choosing the
first factor law positive on a neighborhood of that compact
and of $1$. In fact the tail has positive probability of
lying in any neighborhood of $1$, by the uniform tail
estimate and finitely many restrictions near $1$.

\begin{proposition}[A sum over all remaining scales]\label{sum}
Use angle $q=Zl$ with $Z$ as in \eqref{stationary}
and $l\in V$ independent of arbitrary law. For every
fixed bounded function $f$ of $Z$ Lipschitz on the compact
sets in question, and every baseline $y$ supported on $J$,
\[
 \sum_{r=1}^\infty \Def_{y+r d_I}(f)\le C_f\cost .
\]
The defect uses the entire input $(Z,l)$, including the
unobserved coordinate $l$. The constant may depend on the
innovation law and is independent of $l$'s law, $y$ and
the quotient.
\end{proposition}
\begin{proof}
Fix $m$. Use one record at $y+m d_I$. Take the hidden
word to consist of $X_1,\ldots,X_m$, an independent copy
of $Z$ for the remaining tail, and $l$. Reveal just the
$m$ innovations in order. With $j$ already revealed,
write $Z=Z^{(j)}\delta^j(Z')$ with $Z^{(j)}$ the partial
product. Move the initial frame to $v Z^{(j)} a_{j d_I}$.
It is Haar conditionally on the prefix, is reported by
the changed record, and is independent of the remaining
word. Since $l$ commutes with $a_{d_I}$ this gives
exactly the experiment at $y+(m-j)d_I$ with the original
law of $(Z',l)$. A forecast of $f(Z')$ conditional on the
record has the same variance at fixed remaining word as
at fixed $(Z',l)$, because the record depends only on
these variables.

Express $f(Z')$ as its value at $1$ plus the telescoping
sum of successive changes on truncations. The $k$th
change is bounded by $C e^{-ck}$ and depends on a window
of length $k$. For positions with at least $k$ innovations
remaining use Lemma~\ref{cost}. At the at most $k$ other
positions use the squared supremum bound, realizing the
tail by additional innovations if needed. This enlargement
does not change the variance of the full forecast. By
\eqref{variance} the square root of the sum of expected
defects is a seminorm, namely the norm of the vector of
centered forecasts in a direct sum of $L^2$ spaces.
Its triangle inequality bounds it by
$C\sum_{k\ge1}e^{-ck}\sqrt{k\cost}$.
Square and let $m$ increase.
\end{proof}

\section{A visible flag below equilibrium}\label{prediction}
Here an $i$-flag means the projection $qQ_i$ of a point
in the open cell for $P_J$, $i\in J$. In the coordinates
$q=zl$ of the preceding section for $I=\{i\}$ it is just
$zQ_i$. Predictability means that every bounded continuous
test on the flag manifold can be estimated with mean
squared error tending to zero.

\begin{proposition}\label{visible}
Consider a sequence of experiments \eqref{record} with
shapes $\xi$ supported on $J\ne\varnothing$ and with
\[
 (n-h_\xi)/\cost\longrightarrow\infty .
\]
Suppose all bounded angular tests have vanishing defect
for one fixed prior $\pi$ equivalent to Haar on $N_J^-$.
After taking a subsequence some $i$-flag, $i\in J$, is
predictable.
\end{proposition}
\begin{proof}
The operators have a strongly convergent subsequence
by Lemma~\ref{compactness}, separability and contraction.
We verify invariance in Theorem~\ref{quotient}. If $f(q)$
is predictable, take a fixed $g\in G$. Almost everywhere
in the open cell write
\[
 g q=q' p,\qquad q'\in N_J^-,\quad p\in P_J .
\]
Change the starting frame to $v g^{-1}$. The observed
endpoint from this new frame has angle $q'$ and noise
$a_\xi^{-1}p a_\xi\noise$. On compact subcharts of the
common cells the multiplier is bounded by \eqref{contract}.
The changed angle has fixed law absolutely continuous
with respect to $\pi$. The changed noise laws are uniformly
absolutely continuous with respect to the old one, since
the density is positive continuous and the multipliers
are bounded. Here and below uniform absolute continuity
means that events of probability tending to zero retain
this property. It follows by restricting to compacts and
bounding density ratios, with arbitrarily small omitted
mass. The new frame is still independent Haar. Thus using
the predictor on the changed frame predicts $f(q')$ from
the original record. Bounded predictors suffice by clipping.
Compact exhaustion proves invariance for every $g$.

The limit is consequently the observation of $G/Q$ for
a closed $Q\supseteq P_J$. Such a $Q$ is $P_{J'}$ for
$J'\subseteq J$. To recall the argument, it is a union
of relative Bruhat double cells for $P$. If it contains
the cell of a reduced word it contains the cells of
its simple reflections. Indeed the product of the
successive simple cells is the reduced cell, and all
but one of the factors can tend to the identity. In
each rank-one parabolic the simple cell is dense by
the open cell on its flag space. The double coset
multiplication rule now gives the assertion from the
standard parabolic decomposition, factor by factor.
If $J'$ is nonempty we are done.

Suppose therefore the limit consists of constants.
Write $p_\xi(v,w)$ for the endpoint density in
\eqref{record} under $\pi$, relative to $dw$, and form
the unit vectors
\[
 F_\xi(v,w)=\sqrt{e^n p_\xi(v,w)}
 \quad\text{in } L^2(\mu\otimes\mu).
\]
For $h\in N_J^-$ the change $v\mapsto v h$ translates
the angle prior by $h$. The mean absolute change of
the density (integrated in $dw\,d\mu(v)$) is the
$L^1$ norm of the posterior of
$d(h_*\pi)/d\pi-1$. This tends to zero by the trivial
limit, since $\norm{T^*f}^2=\la f,\Obs_\xi f\ra$,
first for bounded centered tests and then by truncation.
Thus $F_\xi$ is asymptotically invariant under this
subgroup in the first variable, using
$(\sqrt{s}-\sqrt{t})^2\le |s-t|$.

The vectors are uniformly continuous under translations
by $G$ in the first variable, uniformly in the sequence.
For $g\to1$ the angular law changes in total variation
by $o(1)$ by continuity of translation on the flag
measure class (lift the probability to a group density).
On a fixed compact subset of the open cell the factor
$p$ in $gq=q'p$ tends to $1$ uniformly, and so does
$a_\xi^{-1} p a_\xi$, by the same root calculation as
in \eqref{contract}. Hence the noise law changes in
total variation by $o(1)$ uniformly there. Exhaust the
cell and use the square root bound again.

Choose one simple factor meeting $J$. Its intersection
with $N_J^-$ is noncompact. On any subsequence the
positive definite coefficients of $F_\xi$ on this factor
have a further subsequence converging uniformly on compact
sets to a continuous coefficient, by the uniform
continuity just proved. The cyclic unit vector in the
corresponding representation is fixed by the noncompact
subgroup. By Howe--Moore \cite{hm} it is fixed by the
whole factor, since the coefficient of its component
orthogonal to invariant vectors vanishes at infinity.
The limit is therefore the constant one. By the uniform
gap $F_\xi$ approaches the subspace constant in $v$.
Indeed the representation on the complement is a multiple
of $L^2_0(Y)$, and the same gap in the form of a compact
averaging measure applies there. Equivalently, on the
complement a uniformly small displacement on a compact
neighborhood of the gap set and of $1$ gives a small
average squared displacement for the original vectors
at almost all $w$. The triangle inequality, integrating
over small translates, upgrades that average to a
supremum on the gap set.

For each $w$ the column has squared norm one almost
everywhere, by stationarity. Its mean is nonnegative,
so convergence to the indicated subspace gives
$F_\xi\to1$ in norm. The joint record law therefore
approaches $\mu\otimes\mu$ in total variation.
On the other hand, with probability tending to one
\[
 Q_\xi(v,w)\ge \exp\big(-n+(n-h_\xi)/2\big).
\]
To see this, restrict $q,\noise$ to compact sets of
arbitrarily high fixed probability, write $q=k p$ with
$p$ bounded in $P$, and compare to $J_\xi(vk)$ by
Lemma~\ref{compare}, \eqref{contract} and \eqref{tails}.
Under $\mu\otimes\mu$ this event has probability at most
$\exp(-(n-h_\xi)/2)$ by the row sum. This contradiction
excludes the trivial quotient.
\end{proof}

\begin{lemma}[Transferring prediction to shorter shapes]\label{back}
If the $i$-flag is predictable at $\xi$ as above then
it is predictable at any sequence $0\le y\le \xi$ with
$\min_{j\in J}y_j\to\infty$, for any fixed absolutely
continuous angular law on $N_J^-$. Here and below
inequalities on shapes are coordinatewise.
\end{lemma}
\begin{proof}
With $\beta=\xi-y$, append $a_\beta\noise'$ to the
observed endpoint in the physical group, leaving the
transverse component unchanged. Write $\noise=u^-p$
in the open cell $N_J^-P_J$, which has full Haar
measure. The angle and noise for the longer experiment
become
\[
 q'=q(a_y u^- a_y^{-1}),\qquad
 \noise''=a_\beta^{-1}p a_\beta\noise' .
\]
On compact subsets of this chart the angle shift tends
uniformly to $1$ and the new noise multiplier is bounded.
Conditionally on the old noise there, the shifted law
of $q$ is uniformly absolutely continuous with respect
to $\pi$, by continuity in total variation of translations
and equivalence to Haar. The new noise has the same
uniform absolute continuity property against $\psi_G$.
The longer predictor therefore works for $q'Q_i$ with
vanishing error, after compact exhaustion. The flag
distance to $qQ_i$ tends to zero in probability, so it
works for the desired tests. Extra randomization can
always be averaged out under squared loss.
\end{proof}

\section{A bounded loss over an interval}\label{blocks}
We prove Theorem~\ref{threshold}. Suppose first that the
claim fails below the threshold and choose a set $J$
minimal under inclusion for which there exists a sequence
of shapes $x$ supported in $J$ with
\begin{equation}\label{counter}
 L(x)\le n,\qquad D_x/\cost^2\longrightarrow\infty .
\end{equation}
This suffices since $D_x\ge-C$. By the bound at zero
$J\ne\varnothing$. By Lemma~\ref{products}, minimality
and removal of one coordinate, $x_j/\cost^2\to\infty$
for each $j\in J$.

For $1\le t\le D_x/(3L(d_J))$, Lemma~\ref{diff} gives
\[
 n-h_{x+t d_J}\ge 2D_x/3-C\cost .
\]
Use Proposition~\ref{sum} with $I=J$, baseline $x$.
Take countably many stationary priors with densities
bounded below on successively larger compacts exhausting
$N_J^-$, and for each a countable dense family of
compactly supported Lipschitz tests in $L^2$. The mean
defect over this interval tends to zero for each such
test. Choose $t$ in it with all these defects tending
to zero, by diagonal selection. By contraction this holds
for every bounded test for each prior. Restrict any fixed
everywhere positive continuous probability density $\pi$
on $N_J^-$ to the indicated compacts and normalize. By
Lemma~\ref{prior}, first for these restrictions and then
by total variation approximation, all bounded tests have
vanishing defect under $\pi$.

Proposition~\ref{visible} now gives a subsequence and
an $i\in J$ with predictable $i$-flag at $\xi=x+t d_J$.
Write
\[
 y=x-x_i e_i,\quad N'=N_{\{i\}}^-,\quad
 N_J^-=N'\rtimes V,\quad q=zl,\qquad
 \delta(z)=a_i z a_i^{-1}.
\]
By Lemma~\ref{back}, at shapes $y+r e_i$, $r\le x_i$,
the $i$-flag is predictable whenever $r\to\infty$.
In particular this holds on any fixed compactly
supported absolutely continuous prior for $(z,l)$ for
continuous compactly supported tests of $z$, extended
by zero on the boundary of the open cell in $G/Q_i$.
We next obtain an estimate that can be summed in $r$.

\subsection{Coarse decisions with summable errors}
Fix compact neighborhoods $C_z\subset N'$, $C_l\subset V$,
and an identity neighborhood $W\subset N'$.
We will need a decoder which, given the record at
$y+r e_i$, returns $\widehat z$ with $z^{-1}\widehat z\in W$.
Use any fixed compatible metrics on compact sets.

\begin{lemma}\label{coarse}
There are a fixed $R_0$, estimators and numbers $e_r\ge0$
with $\sum_{R_0\le r\le x_i}e_r\le C\cost$ such that
for all sufficiently late members of the sequence
\[
 \int_{C_z\times C_l}
 \pr\{z^{-1}\widehat z\notin W\mid z,l\}\,dz\,dl
 \ \le\ e_r \qquad(R_0\le r\le x_i).
\]
The probability includes the frame and the terminal noises.
The same estimate holds, up to a fixed factor, for terminal
$G$ noise $U$ in place of $\noise$.
\end{lemma}
\begin{proof}
Choose a compact identity neighborhood $H$ of positive
measure in $N_J^-$. Use a product prior $\nu$ of the
form in Proposition~\ref{sum} for $I=\{i\}$, with compact
support and density bounded below on
$H^{-1}(C_z C_l)$. Choose finitely many compactly
supported Lipschitz functions $f_a$ of the $N'$ component
on this compact and a fixed $\epsilon_0>0$ with the
following property. Given $h\in H$ and approximations
to all the $f_a$ at $h^{-1}zl$ to within $\epsilon_0$,
one can recover $z$ with arbitrarily prescribed fixed
small metric error. Indeed $N_J^-$ acts on the $N'$
coordinate independently of the $V$ coordinate, and
the inverse changes on this compact family are uniformly
continuous. Use a finite separating family at the required
resolution, for instance distance functions to a fine
net with a cutoff, and choose a nearest net value.

Write $m_{r,a}$ for the posterior forecast under $\nu$
and $g_{r,a}=\Obs_{y+r e_i}f_a$ for its mean at fixed
angle. For any fixed $\epsilon_1>0$, increasing $R_0$
and discarding an initial part of the sequence gives
\[
 \int\sum_a |g_{r,a}-f_a|^2\,d\nu<\epsilon_1
 \qquad(R_0\le r\le x_i).
\]
Otherwise there is a subsequence with $r\to\infty$
contradicting predictability and Jensen's inequality.
Change the starting frame to $vh$ with $h$ uniform in
$H$ and apply the forecasts to $(vh,w)$. The true new
angle is $h^{-1}zl$. For every fixed $z,l$ in the
specified sets the law of this angle is bounded by
$C\nu$. With $\epsilon_1$ sufficiently small, at most
$1/8$ of the translations have bias exceeding
$\epsilon_0/2$ in any of the tests.

The remaining fluctuations of the forecasts about
$g_{r,a}$, averaged also over frame and terminal noise,
have sum of squares bounded in expectation by
$C\sum_a\Def_{y+r e_i}(f_a)$, uniformly in the original
$z,l$. This follows from the same domination and
\eqref{variance}, since $vh$ is independent Haar for
each translation. For each record take a majority over
translations. Explicitly, on a sufficiently fine finite
net of possible $z$ choose a center whose small ball
contains more than half of the proposed values, with
a default value if none exists. If at least $3/4$ of
the proposals are sufficiently close to $z$, such a
center exists and every such center succeeds by the
triangle inequality. Radii can be chosen uniformly by
compactness. Thus failure forces at least $1/8$ of the
translations to have a large fluctuation. Markov's
inequality and integration give the claim with $e_r$
a constant times the displayed sum of defects. Apply
Proposition~\ref{sum}. Finally the compact noise $U$
has bounded density relative to $\noise$.
\end{proof}

\subsection{Two lifts of a record}
Choose compact identity neighborhoods $C\subset N'$,
$C_l\subset V$ of positive measure and take $z,l$
independent uniform there. From here on use terminal noise
$U$. Choose a compact identity neighborhood $C_0$ in
$N'$ with $C^{-1}C\subset C_0$ and $\delta C_0\subset C_0$,
using boxes in root logarithm coordinates. Fix a symmetric
small $W$ with $WW^{-1}\subset\delta C_0$. Use
Lemma~\ref{coarse} with a fixed sufficiently large $C_z$
as specified below.

\begin{lemma}[First separation]\label{pair}
Take integers $R_0\le u<v'\le x_i$. At shape $s=y+v'e_i$
draw two independent angles $zl,\widetilde z\widetilde l$
from the posterior conditional on the record. Then
\[
 \pr(z^{-1}\widetilde z\notin\delta^{v'-u} C_0)
 \le C\sum_{r=u+1}^{v'}e_r .
\]
\end{lemma}
\begin{proof}
A pair in the event belongs to a unique shell
$z^{-1}\widetilde z\in\delta^k C_0\setminus\delta^{k+1} C_0$,
$0\le k<v'-u$. Cover such pairs by sets in which both
points lie in $z_0\delta^k C_z$, using at most
$C' e^{k m_i}$ such sets. Indeed take a maximal disjoint
family of translates of $\delta^k$ of a fixed small
identity neighborhood with centers in $C$. Its union lies
in a fixed compact set and each translate has volume
comparable to $e^{-k m_i}$ by \eqref{length}. An enlargement
covers $C$ and a further multiplication by $\delta^k C_0$
includes the second point. This fixes $C_z$ independently
of $k$.

On any one of these sets restrict the original angular
measure to the indicated ball, without renormalizing.
The integrated posterior pair mass there can only increase
if we use this restriction also for the denominator.
Indeed, for likelihood $p_q(v,w)$ at angle $q$ and
prior $\nu_0$, the pair law integrated against
$d\mu(v)\,dw$ has angular factor
\[
 \frac{p_q(v,w)\,p_{\tilde q}(v,w)}
 {\int p_b(v,w)\,d\nu_0(b)}\,d\nu_0(q)\,d\nu_0(\tilde q).
\]
Use zero on null rows of this expression. The formula
also holds for a finite nonnormalized prior and has
that prior as each integrated marginal.

Write $z=z_0\delta^k a$ with $a\in C_z$. The start
$v z_0 a_i^k$ is Haar, $l$ commutes with $a_i$, and
the new experiment is precisely the one at
$y+(v'-k)e_i$ with angle $al$. The restricted input
measure is at most $C'e^{-km_i}\,da\,dl$ on the compact
sets. The two rescaled coordinates satisfy
$a^{-1}\widetilde a\notin\delta C_0$, so at least one
must fail the same coarse decision from the common
record. By the marginal formula and Lemma~\ref{coarse}
the mass is at most $C'e^{-km_i}e_{v'-k}$. Summing over
the cover cancels the Jacobian. Summing over shells
proves the lemma.
\end{proof}

\begin{lemma}[The loss on a block]\label{block}
For a fixed sufficiently small $c_0>0$, if
$\sum_{r=u+1}^{v'}e_r\le c_0$ in Lemma~\ref{pair}, then
\[
 D_{y+v'e_i}-D_{y+u e_i}\le C\cost .
\]
\end{lemma}
\begin{proof}
Set $w_0=v'-u$, $s=y+v'e_i$ and $t=y+u e_i$. Use the
same compact angular prior and noise as in
Lemma~\ref{pair}. Write $p(v,w)$ for the resulting
endpoint density. With probability at least $3/4$ under
the true angle and record, the posterior gives mass at
least $1/2$ to the cap $z\delta^{w_0} C_0$ in the $N'$
coordinate, by that lemma and Markov's inequality.
Write $p^{[z]}(v,w)$ for the density with angular measure
restricted to this cap without renormalizing. On this
event $p(v,w)\le2p^{[z]}(v,w)$.

The original lifted step density is at most $C e^{-L(s)}$
in the scaled Haar measure. Indeed at any point the
contributing $q$ have pairwise ratios in
$a_s C_2 a_s^{-1}\cap N_J^-$ for a fixed compact $C_2$,
by compactness of the terminal noise support. This
intersection has volume $O(e^{-L(s)})$ in $N_J^-$ since
all roots contributing to $L(s)$ meet $J$. The angular
density is bounded. The $M$ factor has scaled density one
on $B$. The same lifted density bound holds for the cap
restriction, and, relative to the intermediate frame
$v_*=v z a_i^{w_0}$, the restricted displacements belong to
$(C_3 a_t C_3)\times B$. Indeed
\[
 z\,\delta^{w_0}(a)\,l'\, a_s U
   =z a_i^{w_0}\, a\, l'\, a_t U
 \qquad(a\in C_0,\ l'\in C_l).
\]
By the lower comparison in Lemma~\ref{compare}, before
periodization and then after summing lifts,
\begin{equation}\label{capdensity}
 p^{[z]}(v,w)\le C e^{-w_0m_i} Q_t(v_*,w).
\end{equation}
These comparisons use the densities defined by angular
integration of the lifted noise and periodization, so
they apply simultaneously for all cap centers. These
versions also give the posterior formula by Bayes' rule.

With probability at least $9/10$ one has
$-\log p(v,w)\le h_s+C\cost$. In fact $-\log Q_s(v,w)$
obeys this bound with arbitrarily high fixed probability
by writing $zl=k p_1$ with $p_1$ bounded in $P$ and
using \eqref{tails} at $vk$. Also $Q_s(v,w)/p(v,w)$
has expectation at most one. With probability at least
$9/10$ one has $-\log Q_t(v_*,w)\ge h_t-C\cost$,
since the displacement from $v_*$ is $(l a_t U,b_1)$
and $l$ also decomposes as $k' p_2$ with $p_2$ bounded
in $P$. The start $v_* k'$ is Haar conditionally on the
angular variables. Thus on a set of positive probability
all comparisons hold. Taking logs in \eqref{capdensity}
gives $h_s\ge w_0 m_i+h_t-C'\cost$, as desired.
\end{proof}

\begin{proof}[Conclusion of Theorem~\ref{threshold}]
Subdivide the steps from $R_0$ to $x_i$ into consecutive
blocks of sum at most $c_0$, keeping any single larger
step separately. There are $O(1+\sum e_r)=O(\cost)$
blocks by greedy packing, since two consecutive maximal
blocks together exceed $c_0$. Lemma~\ref{block} bounds
the loss increment on each good block by $O(\cost)$.
The same holds for each exceptional step and for the
initial fixed interval by Lemma~\ref{products}. It follows
that $D_x\le D_y+O(\cost^2)$, contrary to minimality of
$J$ in \eqref{counter}. This proves the claimed bound
when $L(x)\le n$. Otherwise take $z\le x$ with
$n-\max_i m_i\le L(z)\le n$ by following an integer path
from $0$ to $x$. Then $h_x\ge h_z-C\cost$ by
Lemma~\ref{diff}, and $h_x\le n$. This finishes the proof.
\end{proof}

\section{Using the slack for mixing}\label{mix}
Let $\theta_r$ be a probability on $K$ supported within
radius $r$ of $1$, and $\lambda_r$ a probability on $G$
supported in $\mathcal O_r$. Use smooth rescaled bumps in
fixed charts at infinity and normalized Haar on small
open subgroups at finite places. Their densities are
bounded by $C r^{-C}$ and translation on either side by
an element at distance at most $\tau$ from $1$ in the
respective group changes their laws in total variation
by $O(\tau r^{-C})$ for $0<\tau\le r\le r_0$. These facts
follow by change of variables, or local constancy in the
non-Archimedean case. We use $*$ for convolution of
probabilities and $\delta_g$ for a point mass.
Take products of such laws in the case of several factors.
We allow Haar probability on the entire $K$ for $\theta_r$
in the mixing estimate.

For mixing use the following additional assumption on
the physical representation $\pi$ on $L^2_0(Y)$, verified
below for congruence levels. For some fixed $C,c_0>0$
and $d$ ranging over a prescribed compact part of $Z$,
\begin{equation}\label{decay}
 \norm{\pi(\lambda_\tau)\pi(a_y d)\pi(\lambda_r)}
 \le C(r\tau)^{-C}e^{-c_0 L(y)} .
\end{equation}

\begin{lemma}\label{insert}
Let $a=a_x a_y d$ with $d$ in a fixed compact part of $Z$.
The following probabilities on $G$ have total variation
distance $O(\tau r^{-C})$:
\[
 \theta_r *\delta_a *\lambda_r,\qquad
 \theta_r *\delta_{a_x}*\lambda_\tau*\lambda_\tau*
       \delta_{a_y d}*\lambda_r.
\]
\end{lemma}
\begin{proof}
For $h$ in the support of $\lambda_\tau*\lambda_\tau$
use the open cell $h=n^- p$ near $1$, with both factors
within $O(\tau)$ of $1$. Write
$a_x n^- a_x^{-1}=k_0 p_0$ by local Iwasawa sections at
$1$. Both new factors are still within $O(\tau)$ of $1$
by contraction of the negative roots. Thus
\[
 a_x h a_y d=k_0\,a\,p_1,\qquad
 p_1=d^{-1}a_y^{-1}(a_x^{-1}p_0 a_x)p\,a_y d
\]
with $p_1$ within $O(\tau)$ of $1$, by backwards
contraction on $P$ and boundedness of $d$. Absorb $k_0$
and $p_1$ into the outer laws and integrate over $h$.
\end{proof}

\begin{theorem}[Mean total variation]\label{tv}
Under the two frame assumptions and \eqref{decay} there
are $c,\gamma,C_0>0$ such that if $s=L(a)-n\ge C_0\cost^2$
and $e^{-\gamma s}\le r\le r_0$, the kernel $W$ given by
\begin{equation}\label{W}
 (\theta_r*\delta_a*\lambda_r)\ \otimes\
                  \operatorname{Unif}(B)
\end{equation}
satisfies
\[
 \int_Y\norm{W(v,\cdot)-\mu}_{\TV}\,d\mu(v)
       \le C e^{-c s/\cost}.
\]
Under \eqref{fast} this bound improves to $C e^{-c s}$.
One may translate the entire step on the left and right
by fixed group elements, even depending on $a$ and the
quotient. For $s<0$ the distance in each row is at least
$1-C e^{s}$.
\end{theorem}
\begin{proof}
Write $u=\omega(a)$ and take
$x=\floor{n u/L(a)}$, $y=\floor u-x$ and $a=a_x a_y d$.
Then $L(x)=n+O(1)$, $L(y)=s+O(1)$ and $d$ is
bounded. In Lemma~\ref{insert} take
$\tau=e^{-\gamma' s}$ with $\gamma'>\gamma$.
Put the entire $B$ variable into the first part, through
the first $\lambda_\tau$. The density $p_v$ of this
prefix relative to $dw$ satisfies
\begin{equation}\label{prefix}
 p_v(w)\le C(r\tau)^{-C}Q_x(v,w).
\end{equation}
Indeed the lifted density bound of Lemma~\ref{steps}
costs at most the two suprema of the bump densities, and
the support is in the required compact enlargement.

For any small fixed $\eta>0$ the mean mass where
$Q_x(v,w)>e^{-n+\eta s/2}$ under this prefix is at most
$C e^{-c s/\cost}$, or $C e^{-c s}$ under \eqref{fast},
if $C_0$ is sufficiently large in terms of $\eta$.
In fact $-\log Q_x(v,w)$ differs by $O(1)$
from $J_x(vk)$ for the sampled $k\sim\theta_r$, and $vk$
is Haar. Use Theorem~\ref{threshold} and Proposition~\ref{concent}.
Discard that mass. If $\gamma,\gamma'$ are small in terms
of $\eta$, the remaining subprobability rows have densities
relative to $\mu$ at most $e^{\eta s}$ by \eqref{prefix},
hence $L^2(\mu)$ norms at most $e^{\eta s/2}$.

On the orthogonal complement of constants the remaining
convolution has operator norm
$C(r\tau)^{-C}e^{-c_0 L(y)}$ as an upper bound by
\eqref{decay}. The same holds for the adjoint acting on
densities. Choose $\eta<c_0/2$, then $\gamma'$ small
in terms of $\eta$, and finally $\gamma$ sufficiently
small in terms of $\gamma'$ so the error of
Lemma~\ref{insert} is exponentially small. The centered
remaining rows thus have exponentially small $L^2$ norm
after convolution. Restore discarded mass in mean total
variation. This proves the upper bound. Left and right
translations preserve the assertion by invariance of
the starting and reference measures. For the lower bound,
the support of each row has scaled volume $O(e^{L(a)})$
by the geometric volume bound.
\end{proof}

\begin{remark}\label{absorb}
With Haar on $K$ at the start, one may replace the
last bump by any fixed probability density $\lambda$ on
$G$, if only convergence to zero is needed when
$s/\cost^2\to\infty$. Use the theorem with
$r=e^{-\gamma s}$ and further convolve by $\lambda$.
The modified terminal law $\lambda_r*\lambda$ tends
to $\lambda$ in total variation by $L^1$ continuity.
For a product of finite places one can take Haar on $K$
at both ends, with the exponential estimates, since a
small terminal bump is then absorbed exactly.
\end{remark}

\section{Congruence covers and auxiliary observers}\label{arithmetic}
Let $E$ be a number field and $\mathbf G$ absolutely
almost simple and simply connected over $E$. Fix a finite
set $S$ of places, with omitted infinite components
compact. Select a nonempty subset of $S$ at which
$\mathbf G$ is isotropic. Its product of local groups
is $G$, and the remaining product in $S$ is $M$. For a
compact open subgroup $U_0$ of the finite adeles of
$\mathbf G$ outside $S$ and any open subgroup $U'\le U_0$,
put
\[
 \Delta(U')=\{g\in\mathbf G(E):g^{S,\infty}\in U'\},
 \qquad \Gamma_0=\Delta(U_0),\quad\Gamma=\Delta(U'),
 \quad D=[\Gamma_0:\Gamma].
\]
Here $g^{S,\infty}$ retains the finite components outside
$S$. There is no product assumption on $U'$. By the
arithmetic lattice theorem and strong approximation
\cite{pr,rap}, the groups are lattices in $G\times M$,
$D=[U_0:U']$ and
\begin{equation}\label{adelic}
 Y=\Gamma\backslash(G\times M)
 \simeq\mathbf G(E)\backslash\mathbf G(\mathbb A_E)/
             (U'\times K_{\rm omit})
\end{equation}
as probability spaces with their right action. Here
$K_{\rm omit}$ is the entire omitted infinite group.
Indeed strong approximation away from one selected
isotropic place allows reduction of the omitted finite
coordinates into $U'$ and gives the index assertion.
In particular $n=\log(D/b)+O(1)$.

\begin{theorem}\label{levels}
In this setting the frame hypotheses, \eqref{decay}
and \eqref{fast} hold with
\[
 \cost\le C(1+\log\log(D+3)).
\]
If at one fixed good split finite place $w\notin S$
of degree one the subgroup $U'$ is a product of a
principal subgroup in that coordinate and an arbitrary
subgroup on the others, one may take $\cost=O(1)$,
uniformly in the depth. Depth zero is allowed.
\end{theorem}

\subsection{The physical estimate}
We use the uniform automorphic spectral gap and its
matrix coefficient form \cite[Theorem 4.1 and (4.1)]{emmv}.
On mean-zero adelic $L^2$, at each isotropic place $v$,
for $K_v$-finite vectors the bound is
\begin{equation}\label{auto}
 |\la\pi(g)f,h\ra|\le
 (\dim\la K_v f\ra\,\dim\la K_v h\ra)^{1/2}
 \norm{f}_2\norm{h}_2\,\Xi_v(g)^\alpha
\end{equation}
with some $\alpha>0$ independent of the place.
Here $\la K_v f\ra$ denotes linear span and $\Xi_v$
is the Harish-Chandra spherical function. The group is
simply connected, so the constants are precisely the
space removed. By \eqref{adelic} we have the first
frame hypothesis for every physical factor.

At each fixed place $\Xi_v(a_y d)\le C e^{-cL_v(y)}$
for bounded $d\in Z_v$, where $L_v$ denotes the
contribution of that factor. Here is a verification
using the flag description. In the boundary model
$\Xi_v(g)$ is the integral of the square root of the
density of $g_*\nu$ relative to $\nu$, for $K_v$-invariant
probability $\nu$ on the minimal flag. This is the
spherical coefficient of normalized induction of the
trivial character. Choose a largest coordinate $y_i$
in this factor. In Lemma~\ref{weights} every weight
different from the top is lower by a positive multiple
of the $i$th simple root plus a nonnegative sum of the
others, by the simple top on the ray. Except with
probability $O(e^{-c y_i})$ the top coordinate of the
input line is at least $e^{-c' y_i}$ in norm for any
fixed small $c'>0$, using the sublevel estimate of
Lemma~\ref{steps} in smooth flag charts. This coefficient
is nonzero on a dense open cell. The bounded $d$ changes
the input measure by bounded factors. After applying
$a_y$ the projected flag in $\Fl_i$ is therefore in an
exponentially small ball except with exponentially small
probability. The ball itself has exponentially small
invariant measure. Cauchy--Schwarz on its inverse image
and complement proves the assertion.

For \eqref{decay} choose a physical factor with
$L_v(y)\ge L(y)/(\# S)$. The other factors act by
commuting contractions. At a finite place each vector
smoothed by a bump of radius $r$ in that factor is fixed
by an open subgroup of $K_v$ of index $O(r^{-C})$, and
the same holds for the adjoint bump. Use \eqref{auto}.
At infinity smooth a unit vector by the bump and decompose
into $K_v$-isotypic components $f_\tau$, with dimensions
$d_\tau$ of the irreducibles and compact Laplacian
eigenvalues $\lambda_\tau$. The orbit span of each
component has dimension at most $d_\tau^2$, even with
infinite multiplicities, by the matrix algebra acting
on the irreducible factor. For sufficiently large $N$,
\[
 \sum_\tau d_\tau\norm{f_\tau}
 \le\left(\sum_\tau d_\tau^2(1+\lambda_\tau)^{-2N}\right)^{1/2}
       \norm{(1+\Delta_{K_v})^N f}\le C r^{-C},
\]
using the compact Laplacian trace bound and differentiating
the group bump in $L^1$. Apply \eqref{auto} term by term
on both sides. This proves \eqref{decay}.

\subsection{A fixed place with varying depth}
Write $H=\mathbf G(E_w)$ and $K_w=\mathbf G(\Z_p)$
in a split Chevalley model at a good place with
$E_w=\Q_p$. For $U'=U_w\times U''$, right $U_w$-invariants
in the adelic model with the other conditions imposed
give \eqref{adelic}. Compression of a symmetric finite
average on $H$ to these invariants is a reversible
walk, equivariant for every right translation on $Y$.
For each fixed $a\in H$ its double coset gives a uniform
list of at most
$[U_w:U_w\cap a U_w a^{-1}]$ neighbors, counting
multiplicities. This follows by partitioning the left
$U_w$ average into cosets before applying the right
quotient. The formula defines the kernel on actual
frames, including when some neighbors agree.

There is a finite symmetric set in $H$ with a uniform
gap on the mean-zero adelic representation. Indeed the
integral points of a split simply connected Chevalley
model of this type are dense in $K_w$. Use a fixed
finite generating set. In absolute rank at least two
the integral lattice has property (T) \cite{bhv}. In
type $A_1$ use the Selberg congruence gap for
$\SL_2(\Z)$ \cite[Section 2]{lub}. In either case
almost invariance under the set forces vanishing
distance to $K_w$-invariants, since continuous irreducibles
of $K_w$ factor through finite congruence quotients.
Adjoin generators of the Cartan lattice and their
inverses. Almost invariance now implies almost invariance
on compact subsets of $H$ by Cartan decomposition, contrary
to the automorphic gap there. Compression retains this
gap by testing the quadratic form on $U_w$-invariants.

For principal $U_w=K_w(t)$ a fixed $a$ has intersection
containing $K_w(t+C_a)$ by clearing denominators in a
faithful integral embedding. Its index is bounded
independently of $t$ by the bounds on successive matrix
congruence indices. This includes $t=0$ with $K_w(0)=K_w$.
Thus the least positive transition mass is uniformly
bounded below. This proves the fixed-place claim, with
\eqref{fast} immediate for bounded $\cost$.

\subsection{An unused small place}
Choose $r>2\log_2 D$ good split direct factors $K_j$ of
$U_0$ at distinct sufficiently large primes $p_j$ of
degree one. With $r=1+\lfloor2\log_2 D\rfloor$, we may
take $p_j\le C(2+\log D)^C$ by Chebotarev for a fixed
normal extension of $\Q$ containing $E$ and a splitting
field, excluding a fixed finite set. Each $K_j$ is
perfect. In fact it is generated by root groups over
$\Z_{p_j}$, by reduction to the split group over the
residue field and the open cell for the congruence kernel,
using the rank-one formulas generating the coroot units.
Each root group consists of commutators with a coroot
unit whose square differs from one by a unit.

Put $H_j=\prod_{k\le j}K_k$ in these coordinates,
$a_j=[H_j:U'\cap H_j]$, $a_0=1$. The ratio
$a_j/a_{j-1}$ is the index of the projection of
$U'\cap H_j$ in $K_j$. Since $a_r\le D$, at most
$\log_2D$ ratios exceed one. For the other indices $J_0$,
the projection of $U'$ to $H_*=\prod_{j\in J_0}K_j$
is onto. Indeed set their coordinates successively in
decreasing order using elements of $U'\cap H_j$. Hence
$U'\cap H_*$ is normal in $H_*$, by lifting conjugations.
In the quotient of size at most $D$, the images of the
$K_j$ are commuting perfect subgroups. Each nontrivial
one increases the order of the product so far by a factor
of at least two, since if contained in that product it
would commute with itself. Thus at least one $K_j$ is
contained in $U'$, even if the original level couples
the different places. This coordinate splits off.

Use this place, of residue size $p$, and a fixed regular
dominant cocharacter evaluated at $p^{-1}$, denoting
the element by $a$. The quantity $\Xi_w(a)$ is
$O(p^{-1/2})$. Indeed under $K_w$-invariant flag law
the integral opposite open cell $N^-(\Z_p)$ has mass
$1-O(p^{-1})$. Reduction modulo $p$ is uniform on the
finite flag variety, whose big cell has that proportion
by the Bruhat count, and the integral cell is its inverse
image by the open cell coordinates. Conjugation by $a$
sends this integral radical into its first congruence
subgroup. Its image in the flag space reduces to one
point, of probability $O(p^{-1})$. Use Cauchy--Schwarz
on this residue class and its complement in the
boundary formula for $\Xi_w$.

Take the symmetrized $K_w$ double coset of $a$. On
$K_w$-invariants \eqref{auto} gives norm $O(p^{-\alpha/2})$
off constants, at most $1/2$ by our exclusion of small
primes. Its transition lists have size at most $p^C$ by
the same congruence calculation at fixed cocharacter,
using a fixed integral representation of the split model.
Thus $\cost\le C\log p$ and \eqref{fast} holds.
This proves Theorem~\ref{levels}.

\begin{corollary}[Window in log volume]\label{window}
Put $B_D=1+\log\log(D+3)$, or $B_D=1$ for the
fixed-place levels of Theorem~\ref{levels}. For every
shape $a\in Z^+$ and $s=L(a)-n\ge C B_D^2$, the mean
total variation distance in Theorem~\ref{tv} is
$O(e^{-cs})$ down to radii $e^{-\gamma s}$. For negative
$s$ it is at least $1-C e^s$. At finite physical places
this applies to exact double cosets with Haar at both
ends.
\end{corollary}
\begin{proof}
Combine Theorems~\ref{tv} and \ref{levels} and
Remark~\ref{absorb}.
\end{proof}

\section{Lifting and metric approximation}
Retain the arithmetic setting of Section~\ref{arithmetic}
and put $T=D/b$, where $B$ satisfies \eqref{growth}.
For context on density methods and the exponents considered
here see \cite{gk,abn,ggn,jk,aj}. The spectral input here
is a gap, without a sharp density estimate.

\begin{theorem}[Simultaneous lifting and approximation]\label{main}
Fix a compact region $C\subset M$ of positive
measure. There are $\delta,c,C_0>0$ such that the
following holds uniformly for $T$ large and $a\in Z^+$ with
\begin{equation}\label{liftthreshold}
 u=L(a)-\log T\ge C_0 B_D^2 .
\end{equation}
Choose $x,y$ independently uniformly in $\Gamma\backslash\Gamma_0$
and $t,s$ independently with normalized Haar law on $C$.
Except with probability $O(e^{-cu})$ there exists
$\gamma\in\Gamma_0$ with
\[
 x\gamma=y,\qquad
 \gamma_G\in\mathcal O_{e^{-\delta u}}\,a\,\mathcal O_{e^{-\delta u}},
 \qquad t^{-1}\gamma_M s\in B.
\]
The same estimate holds with $a$ replaced by $k_1 a k_2$ for
arbitrary prescribed $k_1,k_2\in K$. The constants may depend
on the fixed data and on $C,A$.
\end{theorem}

In particular for $L(a)\ge(1+\eps)\log T$ with fixed
$\eps>0$ both the radius and the exception bound decay
as powers of $T$. When $M$ is trivial, taking inverses
gives the optimal lifting
property of Golubev and Kamber \cite[Definition 1.4]{gk} in
this setting. At a finite place the Cartan type is exact.
At infinity the error of the Cartan projection is
$O(e^{-\delta u})$. The result is for typical pairs and
does not give a density bound on the exceptional spectrum.
When $D=1$ the same assertion gives the generic metric
approximation exponent on groups and their quotients by
compact subgroups.

The threshold has a counting explanation. Lattice points with
transverse component in a fixed compact set and physical
component in $C_1 a C_1$, $C_1$ fixed compact, number
$O(e^{L(a)})$ by packing disjoint small translates, using
the volume bound of Section~\ref{geometry}. Each one works
with probability $O(b/D)$. Thus for $u<0$ the success
probability even with fixed physical neighborhoods is
$O(e^u)$.

\begin{proof}
Corollary~\ref{window}, with a sufficiently large choice
of $C_0$ in \eqref{liftthreshold}, gives mean total
variation $O(e^{-c_1 u})$ for the step with
$r=e^{-\gamma_1 u}$, including the prescribed translates
by $k_1,k_2$. Let $\rho=e^{-\delta_1 u}$ with
$0<\delta_1<\gamma_1$.
Independently choose $g,h$ uniform on $\mathcal O_\rho$.
For $x=\Gamma v$ and $y=\Gamma v'$ sampled as in the
statement form the two frames
\[
 \Gamma v(g,t),\qquad \Gamma v'(h,s).
\]
Their independent laws have densities at most $C\rho^{-C}$
relative to Haar probability on the quotient, so the joint
density is at most $C^2\rho^{-2C}$, absorbed by increasing $C$
before choosing $\delta_1$. Indeed the
analogous base law has this bound by compactness, bounded
overlap and the polynomial lower bound for $|\mathcal O_\rho|$,
and the cosets give uniform lifts. For two independent
Haar frames the probability that the second is outside the
translated support of the step from the first is bounded
by the mean total variation. Hence the same failure for
the displayed pair is $O(e^{-c_1 u}\rho^{-C})$, which
is $O(e^{-cu})$ for sufficiently small $\delta_1$.

On success there exist $(z,b_1)$ in that compact step
support and $\alpha\in\Gamma$ with
\[
 \gamma=v^{-1}\alpha v'=(g z h^{-1},\,t b_1 s^{-1}).
\]
Then $x\gamma=y$ and the transverse condition holds.
Conjugation by $K$ costs a bounded factor in the radius,
so any sufficiently small $0<\delta<\delta_1$ works in
the physical condition for large $u$. Since the desired
event no longer involves $g,h$, this proves the theorem.
\end{proof}

\begin{corollary}[One pair for all physical targets]\label{allphysical}
Fix the transverse set $B$ and the sampling law in
Theorem~\ref{main}. Write $n=\log T$. There are positive
constants $A_1,c_1,\eta$ such that, for large $T$ and
\[
 U\ge A_1\big(B_D^2+\log(2+n)\big),
\]
outside an event of probability $O(e^{-c_1 U})$ the
\emph{same} sample $(x,y,t,s)$ works for every $g\in G$
with $u_g=L(\kappa(g))-n\ge U$. More precisely each such
$g$ admits a possibly different $\gamma\in\Gamma_0$ with
\[
 x\gamma=y,\qquad t^{-1}\gamma_M s\in B,\qquad
 \gamma_G\in\mathcal O_{\exp(-\eta u_g)}\,g\,
                  \mathcal O_{\exp(-\eta u_g)} .
\]
\end{corollary}
\begin{proof}
For integers $j\ge\floor U$ consider $j\le u_g<j+1$.
By Section~\ref{geometry} write $g=k a_v d k'$ with
$v=\floor{\kappa(g)}$, $d$ in a fixed compact subset of
$Z$ and $k,k'\in K$. Since all coefficients $m_i$ in
\eqref{length} are positive, there are $O((2+n+j)^l)$
possible $v$. For a fixed $v$ only the two outer factors
$k$ and $d k'$ vary. Cover the first compact set by left
error neighborhoods $\mathcal O_r h$ and the second by
right error neighborhoods $h'\mathcal O_r$, with
$r=e^{-\alpha j}$. The number of pairs of neighborhoods
is $O(r^{-q})$ for some fixed $q$, by local charts and
the polynomial volume bounds for balls at finite places.

Choose one actual target from each nonempty cell in
this shell. This keeps the representative in the required
volume range even on a chamber wall. Two targets in a
cell differ by left and right errors of radius $O(r)$,
because their middle factor is identical. In particular
there is no conjugation of an error by $a_v$.
Apply Theorem~\ref{main} to each representative using its
own Cartan decomposition. Choose $\alpha<\delta$ with
$q\alpha<c/4$. The failure probability over all cells is
at most
\[
 C\sum_{j\ge\floor U}(2+n+j)^l e^{-3cj/4}
 \le C'(2+n)^l e^{-cU/2}.
\]
Enlarge $A_1$ to absorb this polynomial and ensure
$\floor U\ge C_0 B_D^2$. On the complementary event
each representative's lift works throughout its cell
with outer errors of radius $O(e^{-\alpha j})$, hence
of radius $e^{-\eta u_g}$ for $\eta=\alpha/2$ and large $U$.
The exceptional event is a countable union, and the argument
never takes a union bound over an uncountable set.
\end{proof}

\subsection{Consequences}
Two features of the threshold are useful. It uses the volume
of a prescribed Cartan direction even if this direction is
singular, and the target may involve all the coordinates of
another group.

\begin{corollary}[Metric exponent]\label{metric}
Let $M$ be a product of Archimedean factors, $C_0$ a compact
subgroup, and $X=M/C_0$ of positive real dimension $d_0$,
with an invariant Riemannian metric. Let $f$ be continuous,
positively homogeneous and strictly positive off zero in
$\cl$. Put
\[
 A_f=\max_{u\in\cl,\ f(u)=1}L(u),\qquad
 H(\gamma)=\exp f(\kappa(\gamma_G)).
\]
For almost every $(x_0,y_0)\in X^2$ in invariant measure,
\[
 \lim_{\rho\downarrow0}
 \frac{\log\inf\{H(\gamma):\gamma\in\Gamma_0,\
              d_X(\gamma_M y_0,x_0)<\rho\}}
      {\log(1/\rho)}
       =\frac{\dim X}{A_f}.
\]
Here $d_X(\cdot,\cdot)$ denotes distance. If $C_0$ is
trivial the same exponent holds for approximation of almost
every single point of $M$ by $\gamma_M$.
\end{corollary}
\begin{proof}
Use $B_\rho=\{u:d_X(u C_0,C_0)\le\rho/2\}$.
It is symmetric, of measure comparable to $\rho^{d_0}$,
and satisfies \eqref{growth} since products have quotient
distance at most the sum. For small $j\rho$ use local
polynomial volume growth and for larger $j\rho$ the at
most exponential growth of metric balls, absorbing the
factor $\rho^{-d_0}\ll j^{d_0}$ in $A^j$ in this latter
range. The exponential bound also follows by covering a
fixed ball by finitely many translates of a smaller one
and iterating along geodesics.

Take $\rho=e^{-k}$ for integers $k\to\infty$ and a
maximizer $u$ for $A_f$. Round down the vector
$(1+\eta)d_0 k u/A_f$ for any fixed $\eta>0$. The associated
$a$ satisfies \eqref{liftthreshold} with excess
$\eta d_0 k+O(1)$
and $D=1$ for large $k$. By Theorem~\ref{main} on a
compact exhaustion, the first Borel--Cantelli lemma and
projection to $X$, almost every pair has the desired
approximant for every sufficiently large $k$, with
$\log H(\gamma)\le (1+\eta)d_0 k/A_f+o(k)$ by bounded
Cartan error and continuity.

Conversely the number of $\gamma$ with $\gamma_M$ in a
fixed compact set and $\log H(\gamma)\le R$ is at most
$C(1+R)^l e^{A_f R}$ by packing as above and
rounding the Cartan projection. A compact set of pairs
only uses such transverse components since $C_0$ is compact.
Each $\gamma$ covers measure $O(e^{-k d_0})$ there at
radius $e^{-k}$. Taking $R=(1-\eta)d_0 k/A_f$ gives a
summable bound. Interpolate by monotonicity and let
$\eta\downarrow0$. For $C_0=\{1\}$ write $x_0=t,y_0=s$.
Approximating $t s^{-1}$ by $\gamma_M$ is equivalent to
approximating $t$ by $\gamma_M s$ up to fixed Lipschitz
factors locally. Change variables and use Fubini.
\end{proof}

\subsection*{Example}
Let $\Gamma_0=\SL_d(\Z[1/p])$, $G=\SL_d(\Q_p)$ and
$M=\SL_d(\R)$, with $d\ge2$. Take the least denominator
$p^k$ as height. For Cartan exponents
$u_1\ge\cdots\ge u_d$ of sum zero the log height is
$u_1\log p$ and $L=(\sum_{i<j}(u_i-u_j))\log p$.
With $u_1=k$, each of the first $j$ partial sums is at
most $jk$ and equality holds simultaneously for
$(k,\ldots,k,-(d-1)k)$. Since $L$ is twice the sum of
the proper partial sums times $\log p$, we obtain
$A_f=d(d-1)$. The exponent is
\[
 \frac{d+1}{d}\quad\text{on }\SL_d(\R),\qquad
 \frac{d+2}{2d}\quad\text{on }\SL_d(\R)/\mathrm{SO}_d(\R).
\]
The second value agrees with the optimal result of
\cite{jk,aj}. The upper bound here uses only the single
extremal Cartan type. For example in the full group one
can require the exact $p$-type above at each large $k$
and attain error $p^{-k(d/(d+1)-\eta)}$ for almost every
point, for every fixed $\eta>0$.

\section{From one-scale information to almost sure counts}\label{discrepancy}
At a target so small that the expected count tends to
zero, mixing for that count is impossible. We give an
interpolation principle that uses mixing only at coarser
scales. It allows unrelated radii and arbitrarily slow
divergence of the total predicted count.

Let $X$ be a homogeneous Riemannian manifold of positive
dimension $d$, with invariant volume and small ball
volume $b(r)\asymp r^d$. Take random locally finite
positive measures $\xi_j$ on $X$ on the same probability
space. They can be deterministic. Put
\[
 N_{j,r}(t)=\xi_j(B(t,r)),\qquad \alpha_{j,r}=V_j b(r)
\]
for positive constants $V_j$. All norms below are in the
common randomness and in $t$ on arbitrary fixed relatively
compact regions, with constants allowed to depend on
the region. Suppose for some $q>1,c>0$ and all $j$ and
$0<r\le r_0$,
\begin{align}
 \norm{N_{j,r}-\alpha_{j,r}}_1
   &\le C\alpha_{j,r}\min(1,\alpha_{j,r}^{-c}),
                     \label{one}\\
 \norm{N_{j,r}}_q^q
   &\le C(\alpha_{j,r}+\alpha_{j,r}^q). \label{more}
\end{align}
We can take $r_0$ within a normal ball chart. In
particular shells of thickness $h\le r$ at radius $r$
have volume $O(r^{d-1}h)$ for small enough radii.

\begin{theorem}[Interpolation of counts]\label{interpolate}
There is a $p\in(1,\min(q,2))$ such that, for arbitrary
fixed small radii $r_j$, $\alpha_j=V_j b(r_j)$,
$k_j=\lfloor\log_2(1/r_j)\rfloor$ and finite scalar
families $w_j$,
\begin{equation}\label{interp}
 \left\|\sum_j w_j(N_{j,r_j}-\alpha_j)\right\|_p^p
 \le C\sum_{m\in\Z}
       \left(\sum_{j:k_j=m}|w_j|\alpha_j^{1/p}\right)^p .
\end{equation}
If every interval $[H,2H]$ contains at most a fixed
number of the $V_j$ counted with multiplicity, then
whenever $S_n=\sum_{j\le n}\alpha_j\to\infty$,
\begin{equation}\label{strong}
 \sum_{j\le n} N_{j,r_j}
 = S_n+O\left(S_n^{1/p}\log^2(2+S_n)\right)
 \qquad\text{almost everywhere}.
\end{equation}
The null set can depend on the sequence of radii. There
is no independence assumption on the measures.
\end{theorem}

\begin{proof}
Work on one coordinate cube in a relatively compact
chart. To avoid any assumption on the positions of
atoms relative to a grid, translate an initial cube
of side $a$ uniformly over a cube of offsets of side $a/2$,
keeping it in the chart. The intersection contains
a fixed smaller cube. Independently of the measures
choose this offset, then choose $t$ with normalized
volume on the translated cube. Estimates in this
probability space imply local estimates on the smaller
cube. Use finitely many such charts on compacts.
Choose $a$ small throughout. Let $P_k$ be conditional
expectation in $t$ on its dyadic cells of side
$\Delta=a 2^{-k}$, retaining the offset and all other
randomness, and put $P_{-1}=0$. In the proof it suffices
to take $r_j$ bounded above by a fixed small constant.
Constants absorb the ratio of this bound to $a$.

Fix one measure and omit $j$. Write $r=r_j$,
$\alpha=V b(r)$, $\beta=V\Delta^d$ and $Z=N_r-\alpha$.
The expected mass of the measure on each fixed compact
is $O(V)$, by integrating \eqref{one} at a fixed radius
on a larger compact. We claim, for some $\eta>0$,
\begin{align}
 \norm{P_k Z}_p &\le C\alpha^{1/p}(r/\Delta)^\eta
                                      &&(\Delta\ge r),\label{low}\\
 \norm{Z-P_k Z}_p &\le C\alpha^{1/p}(\Delta/r)^\eta
                                      &&(\Delta\le r).\label{high}
\end{align}
Here $p$ will be taken sufficiently close to one.

For $\Delta\ge r$, a cell average of an individual ball
indicator is at most $C b(r)/\Delta^d$, and is zero
unless its center is within $C'\Delta$ of $t$. By
\eqref{more}, choosing $a$ small enough,
\[
 \norm{P_k Z}_q\le C\alpha
       (1+\beta^{-(1-1/q)}).
\]
Also $\norm{P_k Z}_1\le C\alpha$. When $\beta\le1$,
interpolation gives
$C\alpha\beta^{-(1-1/p)}
 \asymp C\alpha^{1/p}(r/\Delta)^{d(1-1/p)}$.

When $\beta>1$, take $R=\Delta\beta^{-1/(2d)}$.
If $r\ge R$, \eqref{one} already gives
$\norm{P_k Z}_1\le C\alpha\beta^{-c/2}$. Otherwise,
\[
 \left\|P_k\left(\frac{N_r}{b(r)}
                     -\frac{N_R}{b(R)}\right)\right\|_1
       \le C V\, R/\Delta .
\]
Indeed each center contributes the same normalized
mass to its cell for the two radii unless within
$C R$ of a grid face, including the boundary of the
initial cube. The probability of this exception over
the offset is $O(R/\Delta)$, by summing face strips
in chart coordinates. For $k\ge1$ the offset is uniform
modulo $\Delta$ in each coordinate, and for $k=0$ the two
outer faces give the same bound directly. The cancellation
is exact because cell averages use Riemannian volume:
if $B(x,R)\subset Q$, integrating the indicator of $B(x,s)$
on $Q$ gives $b(s)$ for both $s=r,R$. A center in the
exceptional strip has integrated contribution
bounded by a constant per center. Integrate against
the measure and take expectations. Applying \eqref{one}
at $R$ now gives $\norm{P_k Z}_1\le C\alpha\beta^{-c'}$
with $c'>0$ in both cases. Interpolation gives \eqref{low}:
if $1/p=\theta+(1-\theta)/q$, choose $p$ so that
$\theta c'\ge1-1/p$.

For $\Delta\le r$ the integrated oscillation of a ball
indicator within cells is $O(b(r)\Delta/r)$, by the
shell bound, also for $\Delta$ comparable to $r$. Thus
\[
 \norm{Z-P_k Z}_1\le C\alpha(\Delta/r)^{1/2}
                                \min(1,\alpha^{-c/2}),
\]
by taking the geometric mean with \eqref{one}. The
$q$-norm is $O(\alpha^{1/q}+\alpha)$ by \eqref{more}.
Interpolate with $\theta c/2\ge1-1/p$ to give \eqref{high}.
At comparable scales the same estimates, or direct
interpolation in \eqref{one}--\eqref{more}, give
$\norm{Z}_p\le C\alpha^{1/p}$.

Consequently
\[
 \norm{(P_k-P_{k-1})(N_{j,r_j}-\alpha_j)}_p
      \le C 2^{-\eta|k-k_j|}\alpha_j^{1/p}.
\]
The fixed chart size changes only the constant. For
$1<p<2$ the $p$th power of the norm of a martingale sum
is bounded by a constant times the sum of the $p$th
powers of its differences' norms, including the initial
term. This follows by conditioning in
$|u+v|^p\le |u|^p+p|u|^{p-2}uv+C_p|v|^p$
with derivative zero at $u=0$. Apply it to the sum
in \eqref{interp}, use the triangle inequality at each
$k$ and convolution by the summable geometric kernel
on $\ell^p(\Z)$. Martingale convergence, or \eqref{high},
gives \eqref{interp}.

Under the dyadic multiplicity hypothesis and for
$0\le w_j\le1$ the right side is at most
$C\sum_j w_j\alpha_j$. Indeed, in a single bin $k_j=m$,
put $W=\sum w_j\alpha_j$ there. The $\alpha_j$ have
bounded dyadic multiplicity within the bin. Terms with
$\alpha_j\le W$ contribute at most $C W^{1/p}$ to the
inner sum by a geometric series. The others contribute
at most $W^{1/p-1}\sum w_j\alpha_j$. Empty bins are ignored.

Interpolate the cumulative counts linearly in the
variable $S_n$, starting at zero, and subtract the
identity to obtain $F(t)$. Each increment over an
interval of length $u$ has $p$th moment at most $C u$
by the weighted estimate, including partial end steps.
On the integer grid in $[0,2^k]$, the maximum absolute
increment over aligned dyadic intervals of any one
length has $p$-norm at most $C 2^{k/p}$ by summation.
Decompose each initial interval into at most one of each
length. The grid maximum of $|F|$ has $p$-norm at most
$C(k+1)2^{k/p}$. Between grid points it can grow by at
most one beyond the endpoint maxima by monotonicity of
the counts. Markov's inequality at $k^2 2^{k/p}$ and
Borel--Cantelli prove \eqref{strong}.
\end{proof}

\section{A counting law for arithmetic orbits}\label{counting}
In Section~\ref{arithmetic} take all physical places
finite and $M$ Archimedean. Fix the lattice $\Gamma_0$
and normalize $|K|=1$. Let
$X=M/C_0$ with $C_0$ compact and $X$ of positive
dimension $d$, as in Corollary~\ref{metric}. Use Haar
on $M$ pushed to $X$, ball volume $b(r)$ and covolume
$V_0=|\Gamma_0\backslash(G\times M)|$ before transverse
rescaling. For $\Sigma=K a K$, put
\[
 V_\Sigma=|\Sigma|/V_0,\qquad
 N_{\Sigma,r}(t,s)=
 \#\{\gamma\in\Gamma_0:\gamma_G\in\Sigma,\
                        d_X(t,\gamma_M s)<r\}.
\]
The count includes multiplicity. For the group case
$C_0=\{1\}$ we also use the single-target count
$N_{\Sigma,r}(t,1)$. For comparison, see
\cite{ggnmetric,ggncount,gn} for metric theory and
discrepancy on group varieties. Our moment exponent
is only slightly larger than one. The point is the
range of target sizes, down to and beyond the scale
of one hit.

\begin{theorem}[Shrinking targets]\label{schmidt}
For any sequence of exact physical double cosets
$\Sigma_j$ such that the $V_{\Sigma_j}$ have bounded
dyadic multiplicity, and any sequence of sufficiently
small positive radii $r_j$, put
\[
 S_n=V_0^{-1}\sum_{j\le n}|\Sigma_j| b(r_j).
\]
If $S_n\to\infty$, then for some $p>1$ and almost
every $(t,s)\in X^2$,
\[
 \sum_{j\le n} N_{\Sigma_j,r_j}(t,s)
   = S_n+O_{t,s}\left(S_n^{1/p}\log^2(2+S_n)\right).
\]
If the sum converges there are only finitely many hits
almost everywhere. For $X=M$ both statements also hold
for $s=1$ and almost every $t$. The exponent may be
decreased to hold in both versions.
\end{theorem}

\begin{proof}
For fixed $s$ the count comes from the locally finite
measure with one atom at $\gamma_M s$ for every $\gamma$
of the indicated physical type. Use $s$ as common
randomness on compact regions with normalized volume.
We verify \eqref{one} and \eqref{more}.

In the transverse factor take
$B_r=\{h:d_X(hC_0,C_0)<r\}$, using its closure if
necessary, which changes only null sets. As in the
proof of Corollary~\ref{metric} it satisfies
\eqref{growth}. In $Y$ the step uniform on
$\Sigma\times B_r$ has density $P$ relative to scaled
volume. Its density relative to $\mu$ is $\widehat P=e^nP$.
For $g,h\in K$ and representatives $t',s'$ of $t,s$,
periodization gives
\begin{equation}\label{period}
 \widehat P\big(\Gamma_0(g,t'),\Gamma_0(h,s')\big)
  =\frac{N_{\Sigma,r}(t,s)}{V_\Sigma b(r)} .
\end{equation}
Indeed the relative physical element is
$g^{-1}\gamma_G h$, and the transverse test is
$(t')^{-1}\gamma_M s'\in B_r$. The unscaled covolume
factor is $V_0$. With independent Haar on $K$ and
independent Haar lifts of $t,s$ on compact regions,
the pair of frames has density bounded by a fixed constant
relative to $\mu\otimes\mu$, by compactness, discreteness
and compact fibers. Thus integral upper bounds on the
quotient apply to \eqref{period}.

Here $|\Sigma|\asymp e^{L(a)}$ by Lemma~\ref{caps}
and rounding, since $K$ is open. If
$\alpha=V_\Sigma b(r)$, then $L(a)-n=\log\alpha+O(1)$.
Corollary~\ref{window} and the trivial total variation
bound now give \eqref{one}. To check \eqref{more},
take $x=\lfloor\omega(a)\rfloor$. We have
$P\le C Q_x$ by the lifted density and compact support
comparison. On a sampled step, $-\log Q_x(v,w)$ differs
by $O(1)$ from $J_x(vk)$, with $k$ the initial Haar
rotation. Since the lattice is fixed we have a fixed
auxiliary place and $\cost=O(1)$. Proposition~\ref{concent}
and Theorem~\ref{threshold} give, for some $\delta>0$,
\[
 \int\widehat P^{1+\delta}\,d\mu\,d\mu
   =\E_{\rm step}\widehat P^\delta
   \le C e^{\delta(n-h_x)}
   \le C(1+\alpha^{-\delta}).
\]
Together with \eqref{period} this proves \eqref{more}
for $q=1+\delta$.

For the single-target case use the left invariant
metric on $M$. Restrict to $r\le r_0/2$ and $\tau$ small
enough that $r(1+C\tau)\le r_0$. If $h$ is within $\tau$ of $1$, right
translation by $h$ changes distances by factors between
$1-C\tau$ and $1+C\tau$ by the adjoint action. Hence
$N_{\Sigma,r}(t,1)$ is between
$N_{\Sigma,r(1\pm C\tau)}(th,h)$ in increasing radius
order. Integrate first with a fixed small $\tau$, using
Haar for $h$ on this ball and right invariance of volume.
This proves \eqref{more} and the trivial part of
\eqref{one}. For $\alpha$ large use the two-sided
comparison, the pair bound \eqref{one} on fixed larger
regions and $b(r(1\pm C\tau))=b(r)(1+O(\tau))$.
The single-target $L^1$ error is at most
$C\alpha(\tau+\tau^{-d}\alpha^{-c})$. Take
$\tau=\tau_0\alpha^{-c/(d+1)}$ for $\alpha\ge1$ and fixed small $\tau_0$ for a power saving.
For a right invariant metric instead, invert the group
and the physical types. Haar volumes are unchanged.

Theorem~\ref{interpolate} on compact regions now gives
the divergent assertion, and \eqref{one} and integration
give the convergent one.
\end{proof}

\subsection{Every power of a fixed denominator prime}
For $\SL_m(\Z[1/p_0])$, $m\ge2$ and $p_0$ prime, let
$\Sigma_k$ be the entire shell of least denominator
$p_0^k$ in $\SL_m(\Q_{p_0})$, meaning that the matrix
supremum norm is $p_0^k$ for $k\ge1$. The preceding
counting law holds unchanged for these shells with
arbitrary sufficiently small positive radii $r_k$. In particular the zero--one
criterion is divergence or convergence of
\begin{equation}\label{denom}
 \sum_{k\ge1}p_0^{m(m-1)k}r_k^{\dim X}.
\end{equation}
For the full real group this includes arbitrary
fluctuations around $p_0^{-k m/(m+1)}$. Either side
of the transition may be sampled infinitely often.

To prove the assertion, the Cartan types in the shell
are given by decreasing integer exponents $u_1=k$,
$\sum u_i=0$. Define
$h_j=jk-\sum_{i\le j}u_i\ge0$ for $1\le j<m$.
The volume of each type is comparable to
\[
 p_0^{m(m-1)k-2\sum_{j<m} h_j}.
\]
There is at most one type per tuple, and the zero tuple
occurs. Thus the volume of the whole shell is comparable
to $p_0^{m(m-1)k}$, and for every fixed $\sigma>0$ the
sum over its types of the $\sigma$ powers of their
volumes is bounded by a constant times the $\sigma$
power of the shell volume. For \eqref{one} sum the
individual bounds using both $\alpha$ and
$\alpha^{1-c}$, decreasing $c$ to lie in $(0,1)$.
For \eqref{more} sum the norms using $\alpha^{1/q}$
and $\alpha$. This verifies both hypotheses for the
whole shell. Its volumes have bounded dyadic multiplicity.
Applying Theorem~\ref{interpolate} proves the assertion.

\section{A Gaussian cutoff profile}\label{diffusion}
We return to growing congruence covers, now with $M$
trivial. Let $\bar Y=\Gamma\backslash G/K$ with its
invariant probability $\bar\mu$. Distances in total
variation below are normalized to lie in $[0,1]$.
Set $n=\log|\Gamma\backslash G|=\log D+O(1)$.
The physical groups and base are fixed. Related results
for hyperbolic spaces and buildings include
\cite{gks,bm,cp}.

\begin{lemma}[Radial comparison]\label{radial}
Consider a $K$-bi-invariant random displacement $g$ on
$G$, followed by any fixed $K$-bi-invariant probability
density on $G$. Set $Z=L(\kappa(g))$. Suppose
$w_n/\log^2(2+n)\to\infty$ and $(Z-n)/w_n$ converges
in law to a variable $Z_*$ with no atom at zero.
On the quotient the resulting row distances from
$\bar\mu$ converge to $\pr(Z_*<0)$ in
$L^1(\bar\mu)$ over the starting point.
\end{lemma}
\begin{proof}
Choose $s_n=o(w_n)$ with
$s_n/\log^2(2+n)\to\infty$. Conditional on the Cartan
parameter the displacement is uniform on its double
coset. For $Z\ge n+s_n$ the mean row distance tends to
zero uniformly by Corollary~\ref{window} and
Remark~\ref{absorb}, since $B_D^2=O(\log^2(2+n))$.
This proves the upper bound in mean. For the lower
bound restrict the terminal displacement to a fixed
compact set of probability at least $1-\eps$. The part
with $Z\le n-s_n$ then lies in a set of stationary
probability at most $C_\eps(1+n)^l e^{-s_n}$ for every
start, by rounding and the volume estimate after
Lemma~\ref{caps}, including a final multiplication by
$K$. If $n-s_n<0$ this part is empty. Thus the
limiting lower bound holds uniformly on letting
$\eps\downarrow0$. Together with the mean upper bound
it gives the stated $L^1$ conclusion.
\end{proof}

\begin{theorem}[Brownian motion]\label{brownian}
Take all physical groups Archimedean, a fixed invariant
Riemannian metric on $G/K$, and Brownian motion of
generator $\frac12\Delta$ with $\Delta=\operatorname{div}
\nabla$. Write $L=2\rho$ on the real flat, counting root spaces by real dimension
also for complex factors, with dual
norm from the metric. Put
\[
 t_n(u)=\frac{n+u\sqrt{2n}}{2\norm{\rho}^2}.
\]
At this time, for each fixed $u\in\R$ and $D\to\infty$,
\[
 \int_{\bar Y}
 \left|\norm{P^{\rm heat}_{t_n(u)}(z,\cdot)-\bar\mu}_{\TV}
             -\Phi(-u)\right|\,d\bar\mu(z)\longrightarrow0 ,
\]
where $\Phi$ is the standard normal distribution function.
For normal covers this convergence of the row distances
is uniform over all lifts of any fixed compact subset
of the base. In particular it is uniform for normal
covers of a compact base.
\end{theorem}
\begin{proof}
For clarity we derive the needed scalar limit on the
universal symmetric space. Identify $G/K$ with the
solvable group $N A$ of Iwasawa coordinates $n_0\exp H$.
In this paragraph $A$ is the positive split torus.
The metric is left invariant, the flat is orthogonal
to the nilpotent directions at the identity, and volume
is proportional to $e^{-2\rho(H)}\,dn_0\,dH$ by the
modulus of the $A$ action. On functions of $H$ the
Laplacian is therefore the flat Laplacian minus
$2\partial_{\rho^\sharp}$, since left invariant flat
vector fields are coordinate derivatives at fixed $n_0$.
Thus $H$ started at zero is standard flat Brownian
motion with drift $-\rho^\sharp$. In particular
$-2\rho(H)$ is normal with mean $2\norm{\rho}^2 t$
and variance $4\norm{\rho}^2t$.

Lift the heat law started at $K$ to a bi-invariant
law under $K$. For $g=n_0\exp H\,k$, the $K A N$
projection of $g^{-1}$ is $-H$. The difference between
its $L$ value and $L(\kappa(g^{-1}))$ is tight uniformly
in $t$. Indeed in each representation of
Lemma~\ref{weights} the logarithmic modulus of the
expansion of the top vector under $g^{-1}$ measures
$\chi_i(-H)$ up to a bounded error since $N$ fixes it.
In a Cartan decomposition that expansion is at most the
top norm and at least the top norm times the absolute
top coordinate of an independent Haar rotation of
the vector, up to fixed factors. The coordinate is
nonzero almost surely by the open cell. The weights
span, and $L$ is unchanged by Cartan opposition.
Consequently, at time $t_n(u)-1$ the quantity
$(L(\kappa(g))-n)/\sqrt{2n}$ converges to a standard
normal shifted by $u$. Apply Lemma~\ref{radial} with
the remaining unit of heat as the terminal density.
This argument applies to the projected heat process
also with finite stabilizers.

For normal covers the row distance is constant on lifts
of each base point by deck invariance. Apply the result
at time $t_n(u)-1$, which has the same limit. By
convexity of total variation the row distance at time
$t_n(u)$ is at most the base unit heat average of this
earlier function. Unit heat laws from a compact set of
starts in the fixed base form a compact family in $L^1$,
by lifting locally and continuity of translation of
the universal heat density, then projecting. Their
integrals against uniformly bounded functions converging
in $L^1$ to a constant converge uniformly to the same
constant, by finite approximation and truncation.
The lower bound in Lemma~\ref{radial} is already uniform.
\end{proof}

\begin{corollary}[Uniform profile]
For $d_z(t)=\norm{P^{\rm heat}_t(z,\cdot)-\bar\mu}_{\TV}$,
\[
 \int\sup_{u:t_n(u)\ge0}|d_z(t_n(u))-\Phi(-u)|\,d\bar\mu(z)\to0 .
\]
On normal covers the same supremum tends to zero uniformly in
the starts specified in Theorem~\ref{brownian}.
\end{corollary}
\begin{proof}
Choose finitely many ordered real parameters so the variation
of the normal tail between consecutive parameters and on both
unbounded tails is at most $\varepsilon$. All grid times are
positive eventually. Each distance is nonincreasing by Markov
contraction and belongs to $[0,1]$. Thus the supremum is bounded
by $\varepsilon$ plus the sum of the finitely many grid errors.
Apply the theorem, then send $\varepsilon$ to zero.
\end{proof}

\subsection*{Radial walks on buildings}
For finite physical places the same argument gives a
test for discrete walks. Let $g_1,g_2,\ldots$ be
independent identically distributed bi-$K$-invariant
increments. Write $\zeta(g)$ for the value of $L$ on
the Iwasawa $Z$ component in $K Z N$. Suppose
$m=\E\zeta(g_1)>0$ and
$0<\sigma^2=\Var\zeta(g_1)<\infty$. At step
\[
 \left\lfloor n/m+u\sigma\sqrt n/m^{3/2}\right\rfloor
\]
the row distance to equilibrium tends to $\Phi(-u)$ in
mean absolute error. In fact the Iwasawa projection of
$g_j\cdots g_1$ has $L$ value distributed as the sum of
$j$ independent copies of $\zeta(g_1)$, by the cocycle
identity and right $K$-invariance of each new factor.
Its difference from the Cartan $L$ value is tight by the
same top coordinate argument (with compact $Z$ remainder).
The scalar central limit theorem and Lemma~\ref{radial}
with terminal Haar on the open subgroup $K$ give the
claim. This concerns the orbit of the specified vertex
type $G/K$.

\section*{Research support}
We welcome support from AI research laboratories for model access
and computing time to extend this research and its formal verification.

\end{document}